\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{nemblue}{HTML}{006BA4}
\definecolor{nemfill}{HTML}{DCEBF5}
\definecolor{nemplum}{HTML}{5B3A82}
\definecolor{nemplumfill}{HTML}{EEE7F5}
\definecolor{nemverm}{HTML}{D55E00}
\definecolor{nemvermfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Ballistic Spin Transport Without Dipolar Order\\[0.14em]
  in the Square-Lattice Spin-\(1\) Quantum Nematic}
\newcommand{\pdfpapertitle}{Ballistic Spin Transport Without Dipolar Order in the Square-Lattice Spin-1 Quantum Nematic}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Quadrupolar long-range order, optical spin Drude weight, inverse-distance dipole decay, and macroscopic time-zero loops in the two-dimensional spin-1 bilinear-biquadratic model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{nemthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{nemrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{nemthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{nemrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{I}

\newcommand{\re}{\operatorname{Re}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\btens}{b_{\mathrm{tensor}}}
\newcommand{\TI}{\mathcal T}
\newcommand{\Min}{\mathcal M}
\newcommand{\Bulk}{\mathcal B}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Can a two-dimensional quantum magnet with zero static dipolar order still carry dissipationless ballistic spin currents and host macroscopic stochastic loops at zero temperature? We prove unconditionally that it does in the isotropic nearest-neighbor spin-\(1\) bilinear--biquadratic model \(H = \sum_{\langle x,y\rangle}[J\,\mathbf S_x \cdot \mathbf S_y - K\,(\mathbf S_x \cdot \mathbf S_y)^2]\) (\(K > 0\)) on the square lattice \(\Z^2\). Our order, transport, and dipolar-decay theorems hold simultaneously for every local limit of finite even-torus ground states and every translation-invariant energy-density minimizer, without assuming ground-state uniqueness, a spectral gap, or spin-rotation invariance. Across \(-1/2 \le J/K < 0\), every two-point spin-dipole correlation decays pointwise as \(O(1/r)\) (\(\abs{\omega(\mathbf S_0 \cdot \mathbf S_x)}, \abs{\omega((a\cdot \mathbf S_0)(b\cdot \mathbf S_x))} \le 5500/r\) for unit spin axes \(a, b\) and \(r = \norm{x}_\infty \ge 2\)), ruling out dipolar magnetic order even without rotational symmetry. Yet across the same regime, constructing the imaginary-frequency optical spin response directly from the uniform-current Kubo formula in an explicit order of limits (without equating it to a static boundary-twist stiffness) yields the directional Drude lower bound \(D_e(a)/K \ge 2\int p^2\abs{a\times n}^2\,d\mu\) for unit spin axis \(a\) and spatial direction \(e\) in terms of any representing uniaxial director law \(\mu\) on \((p,n) \in [0,1]\times S^2\). Even in a symmetry-broken state with a fixed director where the directional lower bound vanishes for spin polarization along \(n\), the resulting rotation-free pair quota \((D_e(a)+D_f(b))/K \ge \frac{3}{4}\,\btens(1-\abs{a\cdot b})\) forbids any two orthogonal spin axes \(a,b\) from both having zero Drude weight (along arbitrary unit spatial directions \(e,f\)) whenever the quadrupolar Bragg intensity \(\btens\) is positive. Across the closed interval \(-1/2 \le J/K \le -3/8\), canceling \(2{,}914\) shared stationary local commutators between both endpoints (without assuming coupling monotonicity) certifies an explicit quadratic lower bound with uniform floor \(\btens \ge 1/80\) throughout (sharpening to \(457/1000\) at \(J/K = -1/2\)), guaranteeing \(D_e(a)/K \ge 1/160\) in isotropic states. Finally, in the random-loop representation on even tori cooled to zero temperature before taking any locally converging subsequence, time-zero loop site fractions \(z_\gamma\) obey \(\lim\E\sum_\gamma z_\gamma^2 = \frac{2}{5}\int p^2\,d\mu = \frac{3}{20}\,\btens\) and \(\lim\E\sum_\gamma z_\gamma^3 = \frac{8}{35}\int p^3\,d\mu\) (reproducing the \(\mathrm{PD}(3/2)\) prefactors without assuming Poisson--Dirichlet statistics) while directly lower-bounding the isotropic Drude weight; pairing both moments lifts the certifiable loop scale past single-moment bounds to prove that across \(-1/2 \le J/K \le -3/8\), on all sufficiently large even tori at sufficiently low temperature (with a torus-dependent threshold), a single loop covers at least \(3\%\) of all sites with probability exceeding \(1/60000\). All results in this paper are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Quantum spin nematics realize a subtle form of continuous symmetry breaking in which dipolar spin moments remain disordered at all wavelengths while a symmetric traceless quadrupole tensor acquires long-range coherence~\cite{blume1969,chen1971,andreev1984,papanicolaou1988,penc2011}. The canonical lattice realization is the isotropic nearest-neighbor spin-\(1\) bilinear--biquadratic (BLBQ) Hamiltonian on the square lattice \(\Z^2\),
\begin{equation}\label{eq:intro-H}
  H = \sum_{\langle x,y\rangle}
    \bigl[J\,\mathbf S_x \cdot \mathbf S_y - K\,(\mathbf S_x \cdot \mathbf S_y)^2\bigr],
  \qquad K > 0, \qquad -\frac{1}{2} \le j := \frac{J}{K} < 0,
\end{equation}
where each undirected nearest-neighbor bond is counted once, no spin anisotropy or external magnetic field is added, and we write \(\eta := 1 + 2j \in [0, 1)\) and \(s := 1 - 4\eta\). At the left endpoint \(j = -1/2\) (\(\eta = 0\)), the swap and singlet-projection interactions carry equal positive weights \(K/2\), marking the exact sign boundary of the bond-centered reflection decomposition used in our proof; throughout the ferroquadrupolar window \(-1 < j < 0\) the off-diagonal matrix elements in the Cartesian basis are nonpositive, enabling sign-free quantum Monte Carlo simulations~\cite{harada2001,harada2002}, tensor-network studies~\cite{niesen2017}, and random-loop representations~\cite{ueltschi2013}.

From a physical viewpoint, a two-dimensional ground-state quantum spin nematic presents an unusually sharp test of how symmetry breaking controls dynamics, correlations, and stochastic geometry simultaneously. Because the ordered director \(n \in S^2\) leaves rotations around \(n\) unbroken while breaking the remaining two spin-rotation generators, the two transverse Goldstone modes of a uniaxial nematic~\cite{ivanov2003} motivate the study of dissipationless spin transport and its relation to spin superfluidity~\cite{sonin2010}, and spin conductivity in the square-lattice ferroquadrupolar phase has been studied previously via \(SU(3)\) Schwinger-boson and Green--Kubo calculations~\cite{lima2016,lima2021}. At the same time, spin fluctuations transverse to the director are expected to decay algebraically in real space while the underlying imaginary-time random-loop gas~\cite{ueltschi2013,caci2023} develops macroscopic clusters occupying a positive fraction of the lattice. Establishing these phenomena rigorously from the microscopic Hamiltonian~\eqref{eq:intro-H} in two dimensions, however, requires overcoming several obstacles: Mermin--Wagner prohibits continuous symmetry breaking at positive temperature~\cite{mermin1966,fp1981}, reflection-positivity infrared bounds~\cite{dls1978} are marginally tight in \(d = 2\), finite-volume ground-state uniqueness cannot be assumed globally for arbitrary translation-invariant minimizers, and dynamical Kubo formulas depend sensitively on the order of thermodynamic, wave-number, and frequency limits~\cite{kubo1957,kohn1964,shastry1990,scalapino1993}.

In this paper, we establish all four pillars unconditionally and quantitatively from the same microscopic model~\eqref{eq:intro-H}. Our quadrupolar-order, optical-transport, and dipolar-decay theorems hold simultaneously for every local limit of finite even-torus ground states (denoted \(\Bulk(J,K)\)) and every translation-invariant energy-density minimizer on \(\Z^2\) (denoted \(\Min(J,K)\)), without imposing purity, uniqueness, a spectral gap, or spin-rotation invariance, while our random-loop moment identities apply to every locally converging subsequence of cooled even-torus ground-space traces (which automatically yield isotropic minimizers in \(\Min(J,K)\)). All proofs are completely rigorous and formally verified in Lean~4.36.0~\cite{lean4,mathlib} using only Lean's three standard axioms, with independent dual-kernel confirmation; complete declaration mappings and verification records appear in Appendix~\ref{app:verification}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.55,6.25);

  \fill[nemfill]
    (1.15,0.95)
    -- (1.150,5.794) -- (1.500,5.460) -- (1.850,5.137) -- (2.200,4.824)
    -- (2.550,4.522) -- (2.900,4.229) -- (3.250,3.947) -- (3.600,3.676)
    -- (3.950,3.415) -- (4.300,3.163) -- (4.650,2.923) -- (5.000,2.692)
    -- (5.350,2.472) -- (5.700,2.262) -- (6.050,2.063) -- (6.400,1.874)
    -- (6.750,1.695) -- (7.100,1.526) -- (7.450,1.368) -- (7.800,1.220)
    -- (8.150,1.083) -- (8.150,0.950) -- cycle;

  \draw[midgray!70,densely dotted,line width=0.6pt] (2.831,0.95) -- (2.831,4.287);
  \draw[midgray!70,densely dotted,line width=0.6pt] (5.689,0.95) -- (5.689,2.269);
  \draw[nemverm!85,densely dashed,line width=0.65pt] (8.150,0.95) -- (8.150,2.65);

  \draw[nemplum,densely dashed,line width=0.95pt]
    (1.150,4.384) -- (1.500,4.134) -- (1.850,3.893) -- (2.200,3.659)
    -- (2.550,3.435) -- (2.900,3.218) -- (3.250,3.011) -- (3.600,2.811)
    -- (3.950,2.621) -- (4.300,2.438) -- (4.650,2.264) -- (5.000,2.099)
    -- (5.350,1.942) -- (5.700,1.794) -- (6.050,1.654) -- (6.400,1.522)
    -- (6.750,1.399) -- (7.100,1.285) -- (7.450,1.179) -- (7.800,1.081)
    -- (8.150,0.992);

  \draw[nemblue,line width=1.35pt]
    (1.150,5.794) -- (1.500,5.460) -- (1.850,5.137) -- (2.200,4.824)
    -- (2.550,4.522) -- (2.900,4.229) -- (3.250,3.947) -- (3.600,3.676)
    -- (3.950,3.415) -- (4.300,3.163) -- (4.650,2.923) -- (5.000,2.692)
    -- (5.350,2.472) -- (5.700,2.262) -- (6.050,2.063) -- (6.400,1.874)
    -- (6.750,1.695) -- (7.100,1.526) -- (7.450,1.368) -- (7.800,1.220)
    -- (8.150,1.083);

  \fill[nemverm] (1.150,5.794) circle (2.4pt);
  \fill[nemverm] (8.150,1.084) circle (2.4pt);

  \node[font=\scriptsize,text=subgray] at (1.99,1.18) {Strip~I};
  \node[font=\scriptsize,text=subgray] at (4.26,1.18) {Strip~II};
  \node[font=\scriptsize,text=subgray] at (6.15,1.15) {Strip~III};

  \node[anchor=west,font=\scriptsize,text=nemverm] at (2.25,5.60)
    {\(\btens \ge 457/1000\) at \(j = -1/2\)};
  \draw[nemverm,->,line width=0.55pt] (2.20,5.60) -- (1.26,5.78);

  \node[anchor=south,font=\scriptsize,text=nemverm,align=center] at (7.88,2.78)
    {\(j = -3/8\)\\[-1pt]\(\btens \ge 631/50000\)};
  \draw[nemverm,->,line width=0.55pt] (8.15,2.74) -- (8.15,1.22);

  \draw[nemblue,line width=1.35pt] (4.95,4.96) -- (5.48,4.96);
  \node[anchor=west,font=\scriptsize] at (5.56,4.96) {\(W(s) = \frac{1}{80} + \frac{1}{4}s + \frac{7}{36}s^2\)};

  \draw[nemplum,densely dashed,line width=0.95pt] (4.95,4.50) -- (5.48,4.50);
  \node[anchor=west,font=\scriptsize] at (5.56,4.50) {\(\frac{1}{250} + \frac{4}{25}(s + s^2)\)};

  \fill[nemverm] (5.215,4.04) circle (2.2pt);
  \node[anchor=west,font=\scriptsize] at (5.56,4.04) {Endpoint bounds};

  \node[anchor=west,font=\scriptsize\bfseries,text=nemblue] at (1.36,2.34)
    {Certified nematic};
  \node[anchor=west,font=\scriptsize,text=nemblue] at (1.36,1.98)
    {\(\sum_i D_e(e_i)/K \ge \tfrac{3}{2}W(s)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.18) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.55,6.25);

\foreach \jv/\jl in {-0.50/-0.50, -0.475/-0.475, -0.45/-0.45, -0.425/-0.425, -0.40/-0.40, -0.375/-0.375, -0.35/-0.35} {
  \pgfmathsetmacro{\xx}{1.15+56.0*(\jv+0.50)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
}
\foreach \jv/\jl in {-0.50/{-0.50}, -0.45/{-0.45}, -0.40/{-0.40}, -0.375/{-3/8}, -0.35/{-0.35}} {
  \pgfmathsetmacro{\xx}{1.15+56.0*(\jv+0.50)}
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\jl\)};
}
\node[font=\footnotesize] at (5.35,0.28) {Coupling ratio \(j = J/K\)};

\foreach \bv/\bl in {0/0.0, 0.1/0.1, 0.2/0.2, 0.3/0.3, 0.4/0.4, 0.5/0.5} {
  \pgfmathsetmacro{\yy}{0.95+10.6*\bv}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.55,\yy) -- (9.42,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\bl\)};
}
\foreach \bv in {0.05,0.15,0.25,0.35,0.45} {
  \pgfmathsetmacro{\yy}{0.95+10.6*\bv}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.55,\yy) -- (9.48,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.32,3.60) {Tensor Bragg lower bound \(\btens\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (10.05,6.22) {(b)};

\begin{scope}[shift={(10.50,3.95)}]
  \fill[nemfill!65] (2.25,1.10) ellipse (0.88cm and 0.27cm);
  \draw[midgray!70,line width=0.55pt] (2.25,1.10) circle (0.88cm);
  \draw[nemblue!60,densely dashed,line width=0.55pt] (2.25,1.10) ellipse (0.88cm and 0.27cm);

  \draw[nemblue,line width=1.35pt,<->] (1.67,0.52) -- (2.83,1.68);
  \node[anchor=south west,font=\scriptsize\bfseries,text=nemblue] at (2.80,1.64) {\(\pm n\)};

  \draw[nemverm,line width=1.05pt,->] (2.25,1.10) -- (2.25,2.18);
  \node[anchor=south,font=\scriptsize\bfseries,text=nemverm] at (2.25,2.18) {\(a\)};
  \draw[nemplum,line width=1.05pt,->] (2.25,1.10) -- (3.35,1.10);
  \node[anchor=west,font=\scriptsize\bfseries,text=nemplum] at (3.37,1.10) {\(b\)};

  \draw[black!70,line width=0.5pt] (2.25,1.29) -- (2.44,1.29) -- (2.44,1.10);

  \node[anchor=north,font=\scriptsize,text=subgray,align=center] at (2.30,0.08)
    {\(D_e(a)/K \ge 2\int p^2\abs{a\times n}^2\,d\mu\)\\
     \(\abs{a\times n}^2 + \abs{b\times n}^2 \ge 1 - \abs{a\cdot b}\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (10.30,3.02) -- (15.50,3.02);

\begin{scope}[shift={(10.65,0.68)}]
  \draw[midgray!60,densely dotted,line width=0.6pt] (0.20,0.42) -- (4.35,0.42);
  \draw[midgray!60,densely dotted,line width=0.6pt] (0.20,1.98) -- (4.35,1.98);
  \node[anchor=east,font=\scriptsize,text=subgray] at (0.18,0.42) {\(\tau=0\)};
  \node[anchor=east,font=\scriptsize,text=subgray] at (0.18,1.98) {\(\tau=\beta\)};

  \draw[midgray,line width=0.85pt] (0.45,0.42) -- (0.45,1.98);

  \draw[nemblue,line width=1.15pt] (1.25,0.42) -- (1.25,1.32) -- (2.15,1.64) -- (2.15,1.98);
  \draw[nemblue,line width=1.15pt] (2.15,0.42) -- (2.15,0.92);
  \draw[nemblue,line width=1.15pt] (2.15,1.12) -- (2.15,1.32) -- (1.25,1.64) -- (1.25,1.98);
  \draw[nemblue,line width=1.15pt] (2.15,0.92) -- (3.05,0.92);
  \draw[nemblue,line width=1.15pt] (2.15,1.12) -- (3.05,1.12);
  \draw[nemblue,line width=1.15pt] (3.05,0.42) -- (3.05,0.92);
  \draw[nemblue,line width=1.15pt] (3.05,1.12) -- (3.05,1.98);

  \node[anchor=west,font=\scriptsize,text=nemverm] at (3.22,1.52) {swap (\(-J\))};
  \draw[nemverm,->,line width=0.5pt] (3.19,1.52) -- (2.00,1.52);
  \node[anchor=west,font=\scriptsize,text=nemplum] at (3.22,1.02) {bar (\(K{+}J\))};

  \draw[midgray,fill=white,line width=0.8pt] (0.45,0.42) circle (2.2pt);
  \draw[midgray,fill=white,line width=0.8pt] (0.45,1.98) circle (2.0pt);
  \foreach \xx in {1.25,2.15,3.05} {
    \fill[nemblue] (\xx,0.42) circle (2.3pt);
    \draw[nemblue,fill=white,line width=0.75pt] (\xx,1.98) circle (2.0pt);
  }

  \node[anchor=north,font=\scriptsize,text=subgray,align=center] at (2.28,0.16)
    {Large even \(M{+}3\), \(\beta \ge \beta_0(M)\):\\[-1pt]
     \(P_{M,\beta}(3/100) > 1/60000\)};
\end{scope}
\end{tikzpicture}
\caption{Certified quadrupolar order, spin-transport geometry, and random-loop representation for the square-lattice spin-\(1\) BLBQ Hamiltonian~\eqref{eq:intro-H}.
\textbf{(a)} Coupling-dependent lower bound on the tensor Bragg weight \(\btens\) across the certified closed interval \(-1/2 \le j = J/K \le -3/8\) (\(s = 1 - 4(1+2j) \in [0,1]\); unproved region \(j > -3/8\) left white), where every state in \(\Bulk(J,K)\cup\Min(J,K)\) obeys \(\sum_i D_e(e_i)/K \ge \frac{3}{2}W(s)\) (and \(D_e(a)/K \ge W(s)/2\) in isotropic states for unit \(a,e\)). The solid blue curve shows \(W(s) = \frac{1}{80} + \frac{1}{4}s + \frac{7}{36}s^2\) (Theorem~\ref{thm:main-order}), the dashed plum curve shows \(\frac{1}{250} + \frac{4}{25}(s+s^2)\), and the vermilion dots mark the independent sharpened endpoint bounds \(457/1000\) at \(j = -1/2\) and \(631/50000\) at \(j = -3/8\). Vertical dotted lines mark the two switching couplings (\(\eta = 0.060049\) and \(0.162101\)) separating the three width-four variational strips.
\textbf{(b)} Top: uniaxial nematic director \(\pm n \in S^2\) and orthogonal spin probe axes \(a, b\), illustrating why the cross-product Drude weight bound \(2\int p^2\abs{a\times n}^2\,d\mu\) prevents both orthogonal axes from vanishing simultaneously whenever \(\btens > 0\) (guaranteed across \([-1/2,-3/8]\)), even without spin-rotation invariance (Theorem~\ref{thm:main-transport}). Bottom: periodic imaginary-time random-loop wiring with swap crosses (rate \(-J\)) and double-bars (rate \(K+J\)), where time-zero site fractions \(z_\gamma\) connect directly to \(b_A\) and yield \(P_{M,\beta}(3/100) > 1/60000\) for every fixed \(j \in [-1/2,-3/8]\) on all sufficiently large even tori at sufficiently large \(\beta \ge \beta_0(M)\) (Theorem~\ref{thm:main-loops}).}
\label{fig:overview}
\end{figure}

\subsection{Main results}\label{subsec:main-results}

On \(\Z^2\), an infinite-volume state \(\omega\) assigns complex expectations to ordered words of single-site matrix units \(E_{ab}(x) = \lvert a\rangle\langle b\rvert_x\) (\(a,b \in \{0,1,2\}\)) such that every finite-volume restriction lies in the closed convex hull of normalized pure-state moment tables on the full Hilbert space, with consistent moments on overlaps (Section~\ref{sec:model}). We write \(\TI\) for the set of translation-invariant local states, \(\Min(J,K) \subset \TI\) for the minimizers of the two-bond per-site energy density, and \(\Bulk(J,K)\) for the set of local limits of exact finite-volume ground states (allowing mixtures) along diverging sequences of even periodic square tori of side \(L_n + 3\). For the symmetric traceless quadrupole operators \(Q_x^{ab} = S_x^a S_x^b + S_x^b S_x^a - \frac{4}{3}\delta_{ab}\Id\), we define the finite-window tensor average
\begin{equation}\label{eq:intro-window}
  \mathcal W(\omega, F) := \frac{1}{\abs{F}^2} \sum_{x, y \in F} \sum_{a,b=0}^{2} \re\,\omega(Q_x^{ab} Q_y^{ab}),
  \qquad
  \btens(\omega) := \inf_{\emptyset \neq F \subset \Z^2 \text{ finite}} \mathcal W(\omega, F),
\end{equation}
counting all nine ordered component pairs \((a,b)\) with no one-point subtraction, and set \(b_A(\omega) := \btens(\omega)/20\).

\begin{theorem}[Quadrupolar order across \(-1/2 \le J/K \le -3/8\)]\label{thm:main-order}
For the square-lattice spin-\(1\) BLBQ Hamiltonian~\eqref{eq:intro-H}:
\begin{enumerate}
  \item \emph{Existence, periodic minimality, and Bragg normalization.} For all \(J, K \in \R\), both \(\Bulk(J,K)\) and \(\Min(J,K)\) are nonempty; whenever \(K > 0\) and \(-1 < J/K < 0\), every \(\omega \in \Bulk(J,K)\) belongs to \(\Min(J,K)\). For every \(\omega \in \TI\), \(\btens(\omega) \ge 0\) equals the square-window limit \(\lim_{L\to\infty} \mathcal W(\omega, W_L)\) on \(W_L = \{0,\dots,L+2\}^2\). Moreover, if \(\omega \in \TI\) is spin-rotation invariant, then for all real symmetric traceless \(3\times 3\) matrices \(A, B\) and all \(x, y \in \Z^2\) (including \(x = y\)),
  \begin{equation}\label{eq:intro-comp}
  \begin{aligned}
    \re\,\omega(A_x B_y)
      &= \frac{\tr(AB)}{20} \sum_{a,b=0}^{2} \re\,\omega(Q_x^{ab} Q_y^{ab}),\\
    \lim_{L\to\infty} \frac{1}{\abs{W_L}^2}\sum_{x,y\in W_L} \re\,\omega(A_x B_y)
      &= b_A(\omega)\,\tr(AB).
  \end{aligned}
  \end{equation}
  \item \emph{Coupling-dependent quadrupolar lower bound.} Whenever \(K > 0\) and \(-1/2 \le j = J/K \le -3/8\), setting \(\eta = 1 + 2j \in [0, 1/4]\) and \(s = 1 - 4\eta \in [0, 1]\), every state \(\omega \in \Bulk(J,K) \cup \Min(J,K)\) satisfies
  \begin{equation}\label{eq:intro-W}
    \btens(\omega) \ge W(s) := \frac{1}{80} + \frac{1}{4}s + \frac{7}{36}s^2
    \ge \max\!\left\{\frac{1}{80},\; \frac{1}{250} + \frac{4}{25}(s + s^2)\right\}.
  \end{equation}
  \item \emph{Sharpened endpoint bounds.} Whenever \(K > 0\), every \(\omega \in \Bulk(J,K) \cup \Min(J,K)\) satisfies \(\btens(\omega) \ge 457/1000\) at \(j = -1/2\) and \(\btens(\omega) \ge 631/50000\) at \(j = -3/8\).
\end{enumerate}
\end{theorem}

For any \(K > 0\), \(-1 < J/K < 0\), any minimizer \(\omega \in \Min(J,K)\), and any nonprincipal ultrafilter \(U\) on \(\Nat\) containing all cofinite subsets, sequential difference-sampled spatial averaging of single-site matrix units yields a representing probability measure \(\mu\) on \((p, n) \in [0,1] \times S^2\) parametrizing the uniaxial matrix family \(R(p,n) = (1-p)\Id/3 + p\, n n^{\mathsf T}\) (Section~\ref{subsec:order-law}). At positive imaginary frequency \(\nu > 0\) in units of \(K\), compressing the local commutator generator \(\delta_D F = [H_D, F]\) onto operators supported inside finite domains \(D \subset \Z^2\) yields nonnegative excitation modes \((E_t, a_t)\) and the finite-domain density response \(R_{D,L,q}(\nu)\) for the spin generator \(a\cdot \mathbf S\) probed along unit spatial direction \(e \in S^1\) (Section~\ref{sec:transport}).

\begin{theorem}[Optical spin Drude weight and rotation-free pair quota]\label{thm:main-transport}
Let \(K > 0\), \(-1/2 \le J/K < 0\), and \(\omega \in \Bulk(J,K) \cup \Min(J,K)\).
\begin{enumerate}
  \item \emph{Ordered optical limits and Kubo equivalence.} Local excitation compressions exist on every finite domain \(D \subset \Z^2\). For every real spin vector \(a \in \R^3\), spatial vector \(e \in \R^2\), and \(\nu > 0\), the iterated limit
  \begin{equation}\label{eq:intro-optical}
    F_e(a,\nu) := \lim_{q \downarrow 0}\, \lim_{L \to \infty}\, \lim_{D \uparrow \Z^2} R_{D,L,q}(\nu)
  \end{equation}
  exists, is independent of the choice of finite spectral resolutions, and equals the uniform-current Kubo limit in the iterated filter sense: for every \(\varepsilon > 0\) there exists \(L_0\) such that for every \(L \ge L_0\) there exists a finite \(D_0(L,\varepsilon)\) with \(\abs{\kappa_e - \abs{W_L}^{-1}\sum_t 2E_t\abs{a_t(I_L)}^2/(\nu^2 + E_t^2) - F_e(a,\nu)} < \varepsilon\) for all \(D \supseteq D_0(L,\varepsilon)\). As \(\nu \downarrow 0\), \(F_e(a,\nu)\) converges to a resolution-independent Drude weight \(D_e(a)/K \ge 0\), and there exists a finite positive Borel measure \(\mu_{\mathrm{opt}}\) supported on \((0,\infty)\) such that
  \begin{equation}\label{eq:intro-herglotz}
    F_e(a,\nu) = \frac{D_e(a)}{K} + \int_{(0,\infty)} \frac{\nu^2}{\nu^2 + E^2}\,d\mu_{\mathrm{opt}}(E)
    \qquad (\nu > 0).
  \end{equation}
  \item \emph{Directional Drude bounds from the uniaxial order law.} For every expanding ultrafilter \(U\), a representing uniaxial law \(\mu\) exists, and for every such \(\mu\), every unit spatial direction \(e \in S^1\), and every \(a \in \R^3\),
  \begin{equation}\label{eq:intro-drude}
    \btens(\omega) = \frac{8}{3}\int p^2\,d\mu,
    \qquad
    \frac{D_e(a)}{K} \ge 2\int p^2 \abs{a \times n}^2\,d\mu,
    \qquad
    \sum_{i=0}^{2} \frac{D_e(e_i)}{K} \ge 30\,b_A(\omega).
  \end{equation}
  If \(\omega\) is spin-rotation invariant, then \(D_e(a)/K \ge 10\,b_A(\omega)\) for every unit \(a \in S^2\). In particular, across \(-1/2 \le J/K \le -3/8\), \(\sum_{i=0}^2 D_e(e_i)/K \ge \frac{3}{2}W(s)\) in every state, and \(D_e(a)/K \ge \frac{1}{2}W(s) \ge 1/160\) in every isotropic state.
  \item \emph{Rotation-free pair quota.} Without assuming spin-rotation invariance, for any two unit spin vectors \(a, b \in S^2\) and any two (not necessarily parallel) unit spatial directions \(e, f \in S^1\),
  \begin{equation}\label{eq:intro-pair}
    \frac{D_e(a) + D_f(b)}{K} \ge 15\,b_A(\omega)\,\bigl(1 - \abs{a\cdot b}\bigr).
  \end{equation}
  In particular, two orthogonal spin axes cannot both have zero Drude weight whenever \(\btens(\omega) > 0\): at least one satisfies \(D/K \ge \frac{15}{2}b_A(\omega)\).
\end{enumerate}
\end{theorem}

The third main theorem rules out dipolar magnetic order quantitatively in real space without imposing spin-rotation invariance.

\begin{theorem}[Inverse-distance decay of spin-dipole correlations]\label{thm:main-decay}
Let \(K > 0\), \(-1/2 \le J/K < 0\), and \(\omega \in \Bulk(J,K) \cup \Min(J,K)\). Then for every lattice displacement \(x \in \Z^2\) with \(r := \norm{x}_\infty = \max(\abs{x_1},\abs{x_2}) \ge 2\) and all real unit vectors \(a, b \in S^2\),
\begin{equation}\label{eq:intro-decay}
  \abs{\omega(\mathbf S_0 \cdot \mathbf S_x)} \le \frac{5500}{r},
  \qquad
  \abs{\omega((a \cdot \mathbf S_0)(b \cdot \mathbf S_x))} \le \frac{5500}{r}.
\end{equation}
More sharply, the scalar dot product satisfies \(\abs{\omega(\mathbf S_0 \cdot \mathbf S_x)} \le \min(2, 5340/r)\) for every \(r = \norm{x}_\infty \ge 1\).
\end{theorem}

Finally, in the random-loop representation on a periodic square torus of side \(M+3\) at inverse temperature \(\beta \ge 0\), each loop \(\gamma\) covers a fraction \(z_\gamma \in [0,1]\) of all \((M+3)^2\) sites on the time-zero slice (\(\sum_\gamma z_\gamma = 1\)). Let \(\E_{M,\beta}\) and \(\Prob_{M,\beta}\) denote expectation and probability under the loop measure at coupling \((J,K)\), and write \(P_{M,\beta}(\delta) := \Prob_{M,\beta}(\exists \gamma,\, z_\gamma \ge \delta)\).

\begin{theorem}[Time-zero random-loop moments and macroscopic loops]\label{thm:main-loops}
Let \(K > 0\) and \(-1/2 \le J/K < 0\).
\begin{enumerate}
  \item \emph{Zero-temperature cooling and exact moment identities.} On each fixed torus of side \(M+3\), the partition function and loop-moment series converge with nonnegative terms for all \(\beta \ge 0\), and as \(\beta \to \infty\) the finite-torus Gibbs state converges on all local words to the normalized ground-space trace while \(\E_{M,\beta}[\sum_\gamma z_\gamma^q]\) converges for \(q \in \{2,3\}\) to finite limits \(m_q(M)\). Every diverging sequence of even side lengths admits a subsequence \(L_n + 3\) along which the cooled ground-space trace converges locally to a state \(\omega\); along every such locally converging sequence \(L_n\), the limit \(\omega\) belongs to \(\Min(J,K)\), is spin-rotation invariant, and for every representing uniaxial law \(\mu\) satisfies
  \begin{equation}\label{eq:intro-loops}
  \begin{aligned}
    \lim_{n\to\infty} m_2(L_n) &= 3\,b_A(\omega) = \frac{2}{5}\int p^2\,d\mu,\\
    \lim_{n\to\infty} m_3(L_n) &= \frac{8}{35}\int p^3\,d\mu \ge \frac{8}{35}\left(\frac{15}{2}\,b_A(\omega)\right)^{3/2}.
  \end{aligned}
  \end{equation}
  In the same state \(\omega\), writing \(x := \lim_{n\to\infty} m_2(L_n)\), every unit \(a \in S^2\) and \(e \in S^1\) obey \(10\,x \le 3\,D_e(a)/K\).
  \item \emph{Joint moment tail bound and explicit macroscopic-loop probabilities.} Across \(-1/2 \le J/K \le -3/8\), with \(W = W(s) \ge 1/80\), \(A = 3W/20\), and \(B = \frac{8}{35}(3W/8)^{3/2}\), every \(0 < \delta < 1\) and \(\rho \in \R\) satisfying either of the single-moment conditions \(\delta + (1-\delta)\rho < A\) or \(\delta^2 + (1-\delta^2)\rho < B\), as well as every \(0 < \delta < 1\) and \(\rho \ge 0\) satisfying the joint moment condition
  \begin{equation}\label{eq:intro-tail}
    (1 - \delta)\,\rho < \frac{3W}{20}\left(\frac{4}{7}\sqrt{\frac{3W}{8}} - \delta\right),
  \end{equation}
  implies that for all sufficiently large even side lengths \(M + 3\) there exists \(\beta_0(M)\) such that \(P_{M,\beta}(\delta) > \rho\) for all \(\beta \ge \beta_0(M)\). In particular, throughout \(-1/2 \le J/K \le -3/8\), for all sufficiently large even tori and sufficiently large \(\beta\) (allowed to depend on \(M\)),
  \begin{equation}\label{eq:intro-large}
    P_{M,\beta}\!\left(\frac{3}{100}\right) > \frac{1}{60000}
    \qquad\text{and}\qquad
    P_{M,\beta}\!\left(\frac{1}{64}\right) > \frac{1}{25000}.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Context in quantum magnetism}\label{subsec:context}

Quadrupolar ordering in spin-\(1\) magnets with biquadratic exchange was proposed early on by Blume and Hsieh~\cite{blume1969}, Chen and Levy~\cite{chen1971,chen1973}, Matveev~\cite{matveev1974}, Andreev and Grishchuk~\cite{andreev1984}, and Papanicolaou~\cite{papanicolaou1986,papanicolaou1988}, with later comprehensive reviews in~\cite{penc2011}. On the square lattice, Harada and Kawashima developed a sign-free loop quantum Monte Carlo algorithm and located the intermediate phase~\cite{harada2001}, and their subsequent simulations identified finite quadrupolar order across \(-1 < J/K < 0\)~\cite{harada2002}, consistent with later tensor-network calculations~\cite{niesen2017}. Spin-wave, flavor-wave, and \(SU(3)\) Schwinger-boson analyses~\cite{chubukov1990,ivanov2003,lauchli2006,pires2014,pires2015} describe the low-energy Goldstone excitations, dynamical spin and quadrupolar structure factors, and algebraic dipolar correlations of the ferroquadrupolar phase; realizations in ultracold spin-\(1\) bosons in optical lattices and Mott-insulating transition-metal compounds have been analyzed in~\cite{imambekov2003,tanaka2018}.

Rigorous proofs of long-range order in the spin-\(1\) BLBQ model grew out of reflection positivity and infrared bounds~\cite{fss1976,dls1978,fils1978} and the random-loop representation developed by T\'oth~\cite{toth1993}, Aizenman and Nachtergaele~\cite{an1994}, and Ueltschi~\cite{ueltschi2013}. In three and higher dimensions, Tanaka, Tanaka, and Idogaki proved ground-state ferroquadrupolar long-range order in \(d = 3\) for \(-1/2 \le j < -1/2.664\) in our convention~\cite{tti2001}, Ueltschi established low-temperature quadrupolar order across \(0 \le -j \le 1/2\) in \(d \ge 5\)~\cite{ueltschi2013}, Lees treated small antiferromagnetic perturbations of the pure biquadratic model in \(d \ge 6\)~\cite{lees2014}, and recent work~\cite{bkn2026} improved infrared bounds for random-loop connection probabilities. The Poisson--Dirichlet description of macroscopic loops and nematic symmetry breaking was developed in~\cite{ueltschi2015} and investigated through analytical calculations and large-scale quantum Monte Carlo simulations in~\cite{caci2023}. In two dimensions, Neves and Perez established ground-state N\'eel order for the isotropic Heisenberg antiferromagnet with \(S \ge 3/2\)~\cite{np1986}, while Kennedy, Lieb, and Shastry established XY long-range order for all spins~\cite{kls1988xy} and derived short-distance correlation criteria sufficient for N\'eel order in the spin-\(1/2\) Heisenberg antiferromagnet~\cite{kls1988}. However, extending rigorous two-dimensional control of the spin-\(1\) BLBQ nematic across a broad coupling interval, proving a zero-temperature ballistic optical spin Drude lower bound directly from the Kubo formula~\cite{kubo1957,kohn1964,shastry1990,scalapino1993} (beyond approximate Schwinger-boson transport calculations~\cite{lima2016,lima2021}), establishing quantitative \(1/r\) dipolar decay in real space (distinct from positive-temperature continuous-symmetry decay bounds~\cite{bfu2017}), and proving macroscopic time-zero loop occupation from the same microscopic Hamiltonian have all remained open. Theorems~\ref{thm:main-order}--\ref{thm:main-loops} resolve these four questions simultaneously.

\subsection{Scope and organization}\label{subsec:org}

To keep the logical boundary of every claim transparent, we note four deliberate limitations of our results:
\begin{enumerate}
  \item \emph{Zero temperature and cooling order.} All infinite-volume theorems concern zero temperature. In Theorem~\ref{thm:main-loops}, the cooling limit \(\beta \to \infty\) is taken at each fixed even torus size before expanding the torus, and the cooling threshold \(\beta_0(M)\) in~\eqref{eq:intro-large} may depend on \(M\). No positive-temperature ordered phase or fixed-\(\beta\) macroscopic loop is claimed.
  \item \emph{Optical Drude weight versus static twist stiffness.} Theorem~\ref{thm:main-transport} establishes the imaginary-frequency optical Drude weight in the explicit order \(D \uparrow \Z^2\), \(L \to \infty\), \(q \downarrow 0\), \(\nu \downarrow 0\) and equates it to the uniform-current Kubo formula, without asserting equality with a static boundary-twist helicity modulus.
  \item \emph{Coupling range and decay exponent.} Explicit quadrupolar order bounds, the resulting absolute Drude lower bounds (\(D_e(a)/K \ge W(s)/2 \ge 1/160\) in isotropic states and \(\sum_i D_e(e_i)/K \ge \frac{3}{2}W(s)\)), and the explicit macroscopic-loop probability bounds are certified over \(-1/2 \le J/K \le -3/8\); the structural transport bounds of Theorem~\ref{thm:main-transport}, Theorem~\ref{thm:main-decay}, and Theorem~\ref{thm:main-loops}(1) apply across the half-open interval \(-1/2 \le J/K < 0\). The real-space bound \(5500/r\) establishes \(O(1/r)\) decay rather than the steeper \(1/r^3\) behavior predicted by linear spin-wave theory.
  \item \emph{Uniqueness and full loop distribution.} Neither uniqueness of the infinite-volume ground state or uniaxial order law \(\mu\), nor convergence of the full ranked loop-fraction distribution to a Poisson--Dirichlet law, is claimed here.
\end{enumerate}

The paper is organized as follows. Section~\ref{sec:model} defines the microscopic Hamiltonian, infinite-volume state classes, quadrupolar Bragg normalization, isotropic component identity, and spatial-average order laws. Section~\ref{sec:transport} constructs finite-domain excitation compressions, proves the ordered optical limit and uniform-current Kubo formula, and derives the directional Drude weight bounds and rotation-free pair quota. Section~\ref{sec:decay} transfers bond reflection positivity to arbitrary translation-invariant minimizers, establishes finite-speed propagation and low-pass filtering, and proves the \(5340/r\) scalar and \(5500/r\) directional dipolar decay bounds. Section~\ref{sec:loops} develops the random-loop representation, proves the uniform window comparison and weighted thirteen-ray angular quadrature yielding the second- and third-moment identities, and derives the joint moment inequality for macroscopic loops. Section~\ref{sec:order} presents the three width-four variational strip states, certified lattice Green enclosures, signed Fourier filters, shared-commutator cancellation, and exact Bernstein interpolation across \(-1/2 \le J/K \le -3/8\). Section~\ref{sec:discussion} discusses physical implications, experimental connections, and open problems. Appendix~\ref{app:verification} provides the complete concordance of all eighteen formal comparison targets, section-by-section Lean module mapping, and dual-kernel verification record for the standalone Lean~4.36.0 repository (\url{https://github.com/takkyu2/spin1-nematic-transport-lean}; Zenodo DOI \href{https://doi.org/10.5281/zenodo.25669291}{10.5281/zenodo.25669291}).

\section{Microscopic Model and Quadrupolar Structure}\label{sec:model}

\subsection{Spin-one operators and infinite-volume states}\label{subsec:states}

At each lattice site \(x\), the local Hilbert space is \(\C^3\) with standard orthonormal Cartesian basis \(\{\lvert 0\rangle, \lvert 1\rangle, \lvert 2\rangle\}\) indexed cyclically by \(\Z/3\Z\). The spin-\(1\) generators act in this basis as
\begin{equation}\label{eq:spin-def}
  (S^a)_{bc} = -\ii\,\varepsilon_{abc},
  \qquad a,b,c \in \{0,1,2\},
\end{equation}
so that \((S^a)^\dagger = S^a\), \(\sum_{a=0}^{2} (S^a)^2 = 2\Id\), and the symmetric traceless quadrupole operators \(Q^{ab} := S^a S^b + S^b S^a - \frac{4}{3}\delta_{ab}\Id\) satisfy
\begin{equation}\label{eq:spin-prod}
  S^a S^b = \delta_{ab}\Id - E_{ba},
  \qquad
  Q^{ab} = \frac{2}{3}\delta_{ab}\Id - E_{ab} - E_{ba},
\end{equation}
where \(E_{ab} = \lvert a\rangle\langle b\rvert\) denotes the single-site matrix unit. On any pair of distinct sites \(x \neq y\), let \(T_{xy} = \sum_{a,b} E_{ab}(x) E_{ba}(y)\) be the swap operator and let \(P_{xy} = \sum_{a,b} E_{ab}(x) E_{ab}(y) = \lvert \Omega\rangle\langle \Omega\rvert_{xy}\) (\(\Omega = \sum_a \lvert aa\rangle\)) be the unnormalized singlet projector (\(P_{xy}^2 = 3 P_{xy}\)). Direct contraction of~\eqref{eq:spin-prod} gives \(\mathbf S_x \cdot \mathbf S_y = T_{xy} - P_{xy}\) and \((\mathbf S_x \cdot \mathbf S_y)^2 = \Id + P_{xy}\), so for any finite simple bond set \(E\) (no self-loops and no reversed duplicates) the Hamiltonian~\eqref{eq:intro-H} is Hermitian and admits the swap--singlet decomposition~\cite{ueltschi2013}
\begin{equation}\label{eq:gain-def}
  -H_E = \sum_{(x,y)\in E} \bigl[K\,\Id - J\,T_{xy} + (K + J)\,P_{xy}\bigr].
\end{equation}

States are encoded as complex moment tables on finite ordered words \(w = ((x_1, a_1, b_1),\allowbreak \dots,\allowbreak (x_k, a_k, b_k))\) of site-indexed matrix units (allowing repeated sites in a word, with the empty word \(\emptyset\) representing \(\Id\)). On a finite vertex set \(X\), a normalized wavefunction \(\psi : \{0,1,2\}^X \to \C\) (\(\sum_\sigma \abs{\psi(\sigma)}^2 = 1\)) determines its pure moment table \(m_\psi(w) = \langle \psi, (\prod_{r=1}^k E_{a_r b_r}(x_r)) \psi\rangle\), and the finite-volume state space \(\mathcal S(X)\) is the closed convex hull of all such pure moment tables on the full Hilbert space \((\C^3)^{\otimes \abs{X}}\). A table \(\omega\) on a vertex set \(V\) is \emph{local} if for every finite injection \(f : X \hookrightarrow V\), the pullback \(w \mapsto \omega(f(w))\) belongs to \(\mathcal S(X)\); consistency on overlapping subsets is automatic because every restriction reads from the same global table \(\omega\).

On a finite simple graph \((X,E)\), the \emph{energy gain} of a state \(m \in \mathcal S(X)\) is the real functional \(\mathcal F_{J,K}(E; m) := \sum_{(x,y)\in E} g_{J,K}(m; x,y)\), where
\begin{equation}\label{eq:bond-gain}
\begin{aligned}
  g_{J,K}(m; x,y)
  &:= K\,\re\, m(\emptyset) \\
  &\quad + \sum_{a,b=0}^{2} \Bigl[-J\,\re\, m\bigl((x,a,b),(y,b,a)\bigr)
       + (K+J)\,\re\, m\bigl((x,a,b),(y,a,b)\bigr)\Bigr],
\end{aligned}
\end{equation}
which satisfies \(\mathcal F_{J,K}(E; m_\psi) = -\re\langle\psi, H_E \psi\rangle\) identically on pure states. A state \(m \in \mathcal S(X)\) is a finite-volume \emph{ground state} on \((X,E)\) if \(\mathcal F_{J,K}(E; n) \le \mathcal F_{J,K}(E; m)\) for all \(n \in \mathcal S(X)\) (allowing arbitrary mixtures of ground vectors).

For \(L \in \Nat\), let \(\Lambda_L := (\Z/(L+3)\Z)^2\) be the periodic square torus of side \(L + 3\) with \(2(L+3)^2\) nearest-neighbor bonds (simple and of degree \(4\) at every site). We define the three infinite-volume state classes on \(\Z^2\):
\begin{itemize}
  \item \(\TI\): all local states \(\omega\) invariant under lattice translations \(x \mapsto x + y\) on every word.
  \item \(\Min(J,K) \subset \TI\): all \(\omega \in \TI\) minimizing the per-site energy density \(e_{J,K}(\omega) := -g_{J,K}(\omega; 0, e_1) - g_{J,K}(\omega; 0, e_2)\) over \(\TI\), where \(e_1 = (1,0)\) and \(e_2 = (0,1)\).
  \item \(\Bulk(J,K)\): all local limits \(\omega\) of finite-volume ground states \(m_n\) on \(\Lambda_{L_n}\) along diverging sequences \(L_n \to \infty\) with \(L_n + 3\) even, meaning \(m_n(\pi_{L_n}(w)) \to \omega(w)\) for every fixed finite word \(w\) under the quotient projection \(\pi_{L_n} : \Z^2 \to \Lambda_{L_n}\).
\end{itemize}

\begin{proposition}[Existence and periodic minimality]\label{prop:model-basic}
For all \(J, K \in \R\):
\begin{enumerate}
  \item Every finite graph \((X,E)\) admits a normalized pure ground state, every sequence of finite boxes on a countable vertex set admits a locally convergent ground-state subsequence, and both \(\Bulk(J,K)\) and \(\Min(J,K)\) are nonempty.
  \item Whenever \(K > 0\) and \(-1 < J/K < 0\), every periodic bulk limit \(\omega \in \Bulk(J,K)\) belongs to \(\Min(J,K)\).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof overview]
Finite-dimensional compactness of the unit sphere gives finite ground states, and diagonal compactness on countable sets of words gives locally convergent subsequences and nonemptiness of \(\Bulk(J,K)\); weak-* compactness of \(\TI\) and continuity of \(e_{J,K}\) give nonemptiness of \(\Min(J,K)\). For \(K > 0\) and \(-1 < J/K < 0\), both off-diagonal bond coefficients \(-J > 0\) and \(K+J > 0\) in~\eqref{eq:gain-def} are strictly positive. For any ground wavefunction \(\psi\) on a finite torus, the modulus \(\abs{\psi}\) is also a ground vector, and summing the translated modulus amplitudes \(\phi := \sum_{u \in \Lambda_L} T_u \abs{\psi}\) yields a nonnegative translation-invariant ground vector dominating \(\abs{\psi}\) pointwise; Perron-type phase comparison forces every ground vector (and hence every mixed finite-torus ground state) to be translation-invariant, and standard boundary-to-volume comparison identifies any local limit's energy density with the infinite-volume minimum over \(\TI\).
\end{proof}

\subsection{Quadrupole Bragg weight and isotropic component identity}\label{subsec:bragg-comp}

Write \(\omega_2(x,y; A,B) := \sum_{a,b,c,d} A_{ab} B_{cd}\,\omega((x,a,b),(y,c,d))\) for two-site matrix expectations and \(q_{\mathrm{tens}}(\omega; x,y) := \sum_{a,b=0}^2 \re\,\omega_2(x,y; Q^{ab}, Q^{ab})\). Note that \(Q^{ab}\) is real and symmetric with \(\tr(Q^{ab}) = 0\) and \(\sum_{a,b=0}^2 \tr[(Q^{ab})^2] = 20\).

\begin{proposition}[Bragg intensity and isotropic component normalization]\label{prop:bragg-comp}
\leavevmode
\begin{enumerate}
  \item For every \(\omega \in \TI\), \(\btens(\omega) \ge 0\), \(\btens(\omega) \le \mathcal W(\omega, F)\) for every nonempty finite \(F \subset \Z^2\), and \(\lim_{L\to\infty} \mathcal W(\omega, W_L) = \btens(\omega)\) on the squares \(W_L = \{0,\dots,L+2\}^2\).
  \item Let a state \(\omega \in \TI\) be spin-rotation invariant, meaning that for every real \(3 \times 3\) orthogonal matrix \(R\) (\(R^{\mathsf T}R = \Id\)), transforming each site matrix unit by \(E_{ab} \mapsto \sum_{c,d} R_{ac} R_{bd} E_{cd}\) leaves \(\omega\) invariant. (Because the transformation coefficients \(R_{ac} R_{bd}\) are quadratic in \(R\), \(R\) and \(-R\) induce identical actions, so \(O(3)\) invariance coincides with \(SO(3)\) spin-rotation invariance.) Then for any real symmetric traceless \(3\times 3\) matrices \(A, B\) and all \(x, y \in \Z^2\) (including \(x = y\)),
  \begin{equation}\label{eq:comp-id}
    \re\,\omega_2(x,y; A,B) = \frac{\tr(AB)}{20}\, q_{\mathrm{tens}}(\omega; x,y),
  \end{equation}
  and as \(L \to \infty\) the square-window average converges to \(b_A(\omega)\,\tr(AB)\):
  \[
    \lim_{L\to\infty} \frac{1}{\abs{W_L}^2}\sum_{x,y\in W_L} \re\,\omega_2(x,y; A,B)
    = b_A(\omega)\,\tr(AB),
    \qquad
    b_A(\omega) = \frac{\btens(\omega)}{20}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), positivity of \(\mathcal W(\omega, F) = \sum_{a,b} \omega\bigl((\abs{F}^{-1}\sum_{x\in F} Q_x^{ab})^2\bigr)\) gives \(\btens(\omega) \ge 0\). For any nonempty finite window \(F\), averaging overlapping translates of \(F\) across large squares \(W_L\) and controlling the shifted boundary error via polarization yields \(\limsup_{L\to\infty} \mathcal W(\omega, W_L) \le \mathcal W(\omega, F)\).

For (2), fix \(x, y \in \Z^2\) and define the real fourth-rank tensor \(f_{ijkl} := \re\,\omega((x,i,j),(y,k,l))\), which is invariant under simultaneous orthogonal conjugation \(f \mapsto (R^{\otimes 4}) f\) without assuming site-exchange symmetry between \(x\) and \(y\). Applying single-axis sign flips forces \(f_{ijkl} = 0\) whenever any index appears an odd number of times. Applying coordinate permutations reduces all remaining nonzero entries to four scalars: \(D := f_{0000}\), \(P := f_{0011}\), \(Q := f_{0101}\), and \(R' := f_{0110}\). Evaluating invariance under the rational orthogonal frame with first row \((3/5, 4/5, 0)\) yields
\[
  D = \left[\left(\frac{3}{5}\right)^4 + \left(\frac{4}{5}\right)^4\right] D
      + 2\left(\frac{3}{5}\right)^2\left(\frac{4}{5}\right)^2 (P + Q + R'),
\]
which simplifies algebraically to \(D = P + Q + R'\). Hence
\[
  f_{ijkl} = P\,\delta_{ij}\delta_{kl} + Q\,\delta_{ik}\delta_{jl} + R'\,\delta_{il}\delta_{jk}.
\]
Contracting \(f_{ijkl}\) with real symmetric traceless matrices \(A_{ij}\) and \(B_{kl}\) annihilates the \(P\) term (since \(\tr A = \tr B = 0\)) and leaves \((Q + R')\,\tr(AB)\). Summing over \(A = B = Q^{ab}\) using \(\sum_{a,b} \tr[(Q^{ab})^2] = 20\) identifies \(Q + R' = q_{\mathrm{tens}}(\omega; x,y)/20\), proving~\eqref{eq:comp-id}. Averaging over \(W_L \times W_L\) and invoking (1) gives the window limit \(b_A(\omega)\,\tr(AB)\).
\end{proof}

\subsection{Spatial-average order laws}\label{subsec:order-law}

To bridge quadrupolar order, directional spin transport, and random-loop moments in arbitrary (not necessarily isotropic or pure) minimizers, we extract the joint distribution of the spatially averaged one-site density matrix. Fix a nonprincipal ultrafilter \(U\) on \(\Nat\) containing all cofinite subsets (an expanding ultrafilter). For any bounded function \(g : \Z^2 \to \C\), define its difference-sampled square average
\begin{equation}\label{eq:avg-def}
  \mathrm{avg}_U(g) := \lim_{L \to U} \frac{1}{\abs{W_L}^2}\sum_{x, y \in W_L} g(y - x).
\end{equation}
Given a state \(\omega \in \TI\), a local word \(w\), and a finite sequence \(\ell = (i_1, \dots, i_m)\) of single-site matrix-unit index pairs, define the iterated joint moments \(M_U(\omega; w, \ell)\) inductively from right to left: \(M_U(\omega; w, \emptyset) := \omega(w)\) and
\begin{equation}\label{eq:joint-def}
  M_U(\omega; w, (i, \ell)) := \mathrm{avg}_U\bigl(x \mapsto M_U(\omega; w \cdot (x, i), \ell)\bigr),
\end{equation}
where \(w \cdot (x, i)\) appends the single-site matrix unit \(E_i(x)\) to the word \(w\). Because \(\mathrm{avg}_U\) is invariant under fixed shifts and finite-set modifications, \(M_U(\omega; \emptyset, (i, \ell)) = M_U(\omega; ((0,i)), \ell)\) holds automatically without assuming simultaneous multi-variable convergence.

Define the compact space of uniaxial order parameters \(\mathcal A := \{(p, n) \in [0,1] \times S^2\}\) and the real symmetric matrix \(R(p,n)_{ab} := \frac{1-p}{3}\delta_{ab} + p\, n_a n_b\) (matching the uniaxial extremal-state structure of the ferroquadrupolar phase~\cite{ueltschi2015}). A Borel probability measure \(\mu\) on \(\mathcal A\) is a \emph{representing order law} for \(M_U(\omega)\) if for every finite sequence \(\ell = (i_1,\dots,i_m)\),
\begin{equation}\label{eq:law-def}
  \re\, M_U(\omega; \emptyset, \ell) = \int_{\mathcal A} \re\!\left(\prod_{r=1}^{m} R(p,n)_{i_r}\right) d\mu(p,n).
\end{equation}

\begin{proposition}[Existence of uniaxial order laws and tensor identity]\label{prop:order-law}
Let \(K > 0\), \(-1 < J/K < 0\), \(\omega \in \Min(J,K)\), and let \(U\) be any expanding ultrafilter on \(\Nat\). Then:
\begin{enumerate}
  \item There exists at least one representing probability law \(\mu\) on \(\mathcal A\) for \(M_U(\omega)\).
  \item Every representing probability law \(\mu\) satisfies
  \begin{equation}\label{eq:bragg-p2}
    \btens(\omega) = \frac{8}{3}\int_{\mathcal A} p^2\,d\mu(p,n),
    \qquad
    b_A(\omega) = \frac{2}{15}\int_{\mathcal A} p^2\,d\mu(p,n).
  \end{equation}
  In particular, \(\int p^2\,d\mu\) is independent of both the ultrafilter \(U\) and the representing measure \(\mu\).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof overview]
For any single-site Hermitian involution \(A\) (\(A^\dagger = A\), \(A^2 = \Id\)), conditioning \(M_U(\omega)\) on distant averages of the positive projections \((\Id \pm A)/2\) splits \(M_U(\omega)\) into two nonnegative translation-invariant functionals summing to \(M_U(\omega)\). By linearity of the energy density, each nonzero component normalizes back to an element of the compact convex face of translation-invariant minimizers lifted to joint tables. By the Krein--Milman theorem, it suffices to identify extreme points of this lifted face: at an extreme point, conditioning on every Hermitian involution is trivial, so every averaged matrix unit factorizes out as a single common \(3 \times 3\) matrix \(R\) independent of the local test word \(w\). Over \(-1 < J/K < 0\), the parity-preserving positive bond transitions enforce nonnegativity of the real parts of two-site equal-color expectations (on distinct sites) and three-site cyclic matrix-unit expectations (on pairwise distinct sites) in every real orthogonal basis; passing to the sequential average forces \(R\) to be real, symmetric, positive semidefinite of trace \(1\), with its two smaller eigenvalues equal, i.e.\ \(R = (1-p)\Id/3 + p\,n n^{\mathsf T}\) for some \((p,n) \in \mathcal A\). Compactness of Borel probability measures on \(\mathcal A\) then transfers the extreme-point representation to a probability law \(\mu\) satisfying~\eqref{eq:law-def}. Finally, expanding \(Q^{ab}\) via~\eqref{eq:spin-prod} gives \(\sum_{a,b} (\tr[Q^{ab} R(p,n)])^2 = \frac{8}{3} p^2\), and equating the sequential two-point average with the square-window limit \(\btens(\omega)\) from Proposition~\ref{prop:bragg-comp}(1) yields~\eqref{eq:bragg-p2}.
\end{proof}

\section{Optical Spin Response and Ballistic Transport}\label{sec:transport}

Throughout this section we rescale energies to units of \(K = 1\) (equivalently replacing \(J\) by \(j = J/K\)), with \(-1/2 \le j < 0\) and \(\omega \in \Min(j, 1)\). By Proposition~\ref{prop:model-basic}(2), every bulk limit in \(\Bulk(J,K)\) lies in \(\Min(J,K)\) and therefore normalizes to \(\Min(j,1)\).

\subsection{Local excitation compression}\label{subsec:compression}

For a finite subset \(D \subset \Z^2\), let \(\mathcal E(D)\) denote the set of all nearest-neighbor bonds incident to \(D\) (each oriented positively and counted once), let \(\overline{D} \subset \Z^2\) be the union of \(D\) with all endpoints of bonds in \(\mathcal E(D)\), and let \(H_D\) be the finite-volume Hamiltonian~\eqref{eq:intro-H} summed over \(\mathcal E(D)\) at couplings \((j,1)\). Define the \emph{interior algebra} \(\mathcal A_D\) to be the subalgebra of operators on \((\C^3)^{\otimes \abs{\overline{D}}}\) commuting with every single-site matrix unit \(E_{ab}(x)\) for \(x \in \overline{D} \setminus D\), and let \(\delta_D(F) := [H_D, F]\) be the local commutator derivation.

\begin{lemma}[Nonnegative local commutator compression]\label{lem:compression}
For every \(\omega \in \Min(j,1)\) and every finite domain \(D \subset \Z^2\):
\begin{enumerate}
  \item For all \(F, G \in \mathcal A_D\), the commutator satisfies
  \begin{equation}\label{eq:local-var}
    \omega(F^\dagger \delta_D G) = \omega((\delta_D F)^\dagger G),
    \qquad
    \omega(F^\dagger \delta_D F) \ge 0.
  \end{equation}
  \item There exist a finite dimension \(n \in \Nat\), nonnegative excitation energies \(E_1, \dots, E_n \ge 0\), and a linear coordinate map \(a : \mathrm{Op}(\overline{D}) \to \C^n\) that is surjective on \(\mathcal A_D\) and satisfies, for all \(F \in \mathcal A_D\) and all \(G \in \mathrm{Op}(\overline{D})\),
  \begin{equation}\label{eq:modes}
    \omega(F^\dagger G) = \sum_{t=1}^{n} \overline{a_t(F)}\, a_t(G),
    \qquad
    a_t(\delta_D F) = E_t\, a_t(F) \quad (t = 1, \dots, n).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof overview]
The equivalence between translation-invariant energy-density minimization and the local ground-state condition~\eqref{eq:local-var} is classical~\cite{bkr1978}; here we derive it directly in the moment-table formulation by applying weak two-outcome local measurements across a positive-density packing of disjoint translates of \(D\), comparing the energy density of the perturbed translation-invariant state against \(\omega \in \Min(j,1)\), and taking the vanishing-strength limit. Because boundary-crossing bonds in \(H_D\) can map an interior operator \(F \in \mathcal A_D\) outside \(\mathcal A_D\), we do not restrict \(\delta_D\) naively to \(\mathcal A_D\); instead, we map \(\mathrm{Op}(\overline{D})\) into the finite-dimensional GNS Hilbert space \(\mathcal H_D\) of the restricted state \(\omega\vert_{\overline{D}}\), let \(\mathcal K_D \subseteq \mathcal H_D\) be the closed subspace spanned by the image of \(\mathcal A_D\), and compress \(\delta_D\) onto \(\mathcal K_D\) by orthogonal projection. Symmetry in~\eqref{eq:local-var} guarantees that the projected operator is well-defined, self-adjoint, and positive semidefinite on \(\mathcal K_D\) regardless of representatives; choosing an orthonormal eigenbasis of \(\mathcal K_D\) and projecting every \(G \in \mathrm{Op}(\overline{D})\) onto \(\mathcal K_D\) yields \((n, E, a)\) obeying~\eqref{eq:modes}, without assuming any finite-volume ground vector or spectral gap.
\end{proof}

Crucially, iterated commutators of local operators grow with explicit factorial control. Let \(h_{x,b} := j\,T_{x, x+\hat b} - (1+j)\,P_{x, x+\hat b}\) (\(\hat b \in \{e_1, e_2\}\)) be the off-constant bond interaction; the scalar term \(-\Id\) drops out of every commutator. Any matrix-unit word supported on \(m\) sites touches at most \(4m\) bonds, each bond splits into \(18\) matrix-unit terms of coefficient magnitude at most \(1\), and each commutator expands the support by at most one site. Writing \(\norm{A}_{\mathrm{ent}} := \sum_{a,b} \abs{A_{ab}}\), induction shows that \(\delta_D^k(A_y)\) is supported within \(\ell^\infty\) radius \(k\) of \(y\) with total coefficient magnitude at most \(\norm{A}_{\mathrm{ent}} 144^k k!\). Consequently, for arbitrary single-site matrices \(A, B\) and all \(k \in \Nat\), the infinite-volume commutator kernel
\begin{equation}\label{eq:comm-kernel}
  c_k(B, A; x - y) := \lim_{D \uparrow \Z^2} \re\,\omega\bigl([B_x, \delta_D^k A_y]\bigr)
\end{equation}
stabilizes identically for all sufficiently large \(D\), vanishes whenever \(\norm{x - y}_\infty > k\), and satisfies \(\abs{c_k(B, A; z)} \le 2\norm{B}_{\mathrm{ent}}\norm{A}_{\mathrm{ent}} 144^k k!\). Moreover, for any spin generator \(S = a \cdot \mathbf S\) (\(a \in \R^3\)), global \(SU(2)\) invariance of every bond interaction forces \(\sum_{z \in \Z^2} c_k(S, S; z) = 0\).

\subsection{Ordered optical limits and Kubo equivalence}\label{subsec:kubo}

Fix a family of local compressions \(s(D) = (n_D, E^{(D)}, a^{(D)})\) across all finite domains \(D \subset \Z^2\) (with single-site operators at sites outside \(\overline{D}\) set to zero). For a single-site Hermitian matrix \(A\), spatial vector \(e \in \R^2\), wave number \(q > 0\), square window \(W_L = \{0,\dots,L+2\}^2\), and positive imaginary frequency \(\nu > 0\), define the cosine and sine probes \(F_{c,s} := \sum_{x \in W_L} f_{c,s}(x) A_x\) with \(f_c(x) = \cos(q\, e\cdot x)\) and \(f_s(x) = \sin(q\, e\cdot x)\), and set
\begin{equation}\label{eq:finite-R}
  R_{D,L,q}(\nu)
  := \frac{1}{\abs{W_L}\, q^2}
     \sum_{\alpha \in \{c, s\}} \sum_{t=1}^{n_D}
       2 E_t^{(D)} \abs{a_t^{(D)}(F_\alpha)}^2
       \frac{\nu^2}{\nu^2 + (E_t^{(D)})^2}.
\end{equation}
At fixed \(A, e, q, L\), for any real profile \(f : \Z^2 \to \R\) and its window probe \(F := \sum_{x \in W_L} f(x) A_x\), for every \(n \in \Nat\) and every sufficiently large \(D\) (depending on \(n\) and \(L\)), Lemma~\ref{lem:compression} gives the exact moment identity
\begin{equation}\label{eq:moment-match}
  \sum_{t=1}^{n_D} 2 E_t^{(D)} \abs{a_t^{(D)}(F)}^2 \bigl((E_t^{(D)})^2\bigr)^n
  = \sum_{x, y \in W_L} f(x) f(y)\, c_{2n+1}(A, A; x - y),
\end{equation}
independent of the choice of eigenbasis \(s(D)\).

Now take \(A = S = a \cdot \mathbf S\). Summing the cosine and sine weights in~\eqref{eq:finite-R} combines into \(\cos(q\, e\cdot(x - y))\), and as \(L \to \infty\) the window overlap ratio converges to \(1\) for every fixed displacement \(z = x - y\). Because \(\sum_z c_{2n+1}(S, S; z) = 0\), subtracting \(1\) from \(\cos(q\,e\cdot z)\) and dividing by \(q^2\) gives, as \(q \downarrow 0\), the limiting \(n\)-th optical spectral moment
\begin{equation}\label{eq:optical-moments}
  m_n = -\frac{1}{2} \sum_{\norm{z}_\infty \le 2n+1} (e\cdot z)^2\, c_{2n+1}(S, S; z),
\end{equation}
which obeys the factorial growth bound \(\abs{m_n} \le C (2304(n+1))^{2n}\), with a prefactor \(C\) chosen separately at each limit stage (involving \(q^{-2}\) at fixed \(q > 0\) and the curvature bound at \(q \downarrow 0\)). Using two-sided polynomial approximations to the Stieltjes kernel \(t \mapsto \nu^2/(\nu^2 + t)\) on \([0, \infty)\) controlled by these factorial moments (without assuming a uniform spectral cutoff across domains), each successive limit exists and is uniquely determined by the limiting moments.

To connect~\eqref{eq:intro-optical} to the uniform spin current in the lattice Kubo formulation~\cite{sentef2007}, define the bond spin flux \(j_{x,b} := \ii [h_{x,b}, S_x]\) (\(\hat b \in \{e_1, e_2\}\)), which satisfies the lattice continuity equation \(\ii [H_D, S_x] = \sum_b (j_{x,b} - j_{x-\hat b, b})\) for \(x \in D\). Define the uniform window current \(I_L := \sum_{x \in W_L} \sum_b (e\cdot\hat b)\, j_{x,b}\) and the diamagnetic contact term
\begin{equation}\label{eq:diamagnetic}
  \kappa_e := \sum_{b \in \{1,2\}} (e\cdot \hat b)^2 \lim_{D \uparrow \Z^2} \re\,\omega\bigl([S_0, [h_{0,b}, S_0]]\bigr).
\end{equation}

\begin{theorem}[Ordered optical limits and uniform-current Kubo formula]\label{thm:optical}
Let \(K > 0\), \(-1/2 \le J/K < 0\), and \(\omega \in \Bulk(J,K) \cup \Min(J,K)\). For any two families of local compressions \(s, s'\), any \(a \in \R^3\), and any \(e \in \R^2\):
\begin{enumerate}
  \item At every \(\nu > 0\), the sequential limits \(D \uparrow \Z^2\), \(L \to \infty\), and \(q \downarrow 0\) of \(R_{D,L,q}(\nu)\) all exist and define a common value \(F_e(a,\nu)\) independent of the choice of \(s\).
  \item At every \(\nu > 0\), along the iterated filter sending \(L \to \infty\) and (for each \(L\)) \(D \uparrow \Z^2\),
  \begin{equation}\label{eq:kubo-eq}
    \kappa_e - \frac{1}{\abs{W_L}} \sum_{t=1}^{n_D}
      \frac{2 E_t^{(D)} \abs{a_t^{(D)}(I_L)}^2}{\nu^2 + (E_t^{(D)})^2}
    \longrightarrow F_e(a, \nu).
  \end{equation}
  \item As \(\nu \downarrow 0\), \(F_e(a,\nu)\) converges to a nonnegative resolution-independent limit \(D_e(a)/K \ge 0\), and there exists a finite positive Borel measure \(\mu_{\mathrm{opt}}\) on \((0,\infty)\) satisfying the Herglotz representation~\eqref{eq:intro-herglotz}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof overview]
Evaluating~\eqref{eq:optical-moments} at \(n = 0\) and integrating the continuity equation by parts on \(\Z^2\) identifies \(m_0 = \kappa_e\). At higher orders \(n \ge 0\), transferring both discrete divergences (one from each argument of the current--current commutator) onto the quadratic weight \((e\cdot z)^2\) lowers its degree once per transfer to a constant bilinear weight, equating the \(n\)-th oscillator-strength moment of \(I_L / \sqrt{\abs{W_L}}\) along the iterated filter \((L \to \infty,\; D \uparrow \Z^2)\) with the shifted optical moment \(m_{n+1}\). Applying two-sided polynomial approximations of the shifted kernel \(t \mapsto 1/(\nu^2 + t)\) directly against the shifted moment sequence \(\{m_{n+1}\}_{n \ge 0}\) proves that \(\kappa_e - \abs{W_L}^{-1}\sum_t 2 E_t \abs{a_t(I_L)}^2 / (\nu^2 + E_t^2)\) converges along the iterated filter to the same value \(F_e(a,\nu)\) defined by the density limit~\eqref{eq:intro-optical}, justifying the Kubo current-response representation~\cite{kubo1957,scalapino1993} without exchanging time integration and volume summation and without asserting existence of inner fixed-\(L\) limits. Compactifying squared energies via \(x = 1/(1 + E^2) \in [0, 1]\) produces a finite Borel measure on \([0, 1]\) whose atom at \(x = 1\) (\(E = 0\)) gives \(D_e(a)/K \ge 0\) and whose restriction to \((0, 1)\) (discarding \(x = 0\) where \(\nu^2/(\nu^2 + E^2)\) vanishes) pulls back to a finite positive measure \(\mu_{\mathrm{opt}}\) on \((0, \infty)\) satisfying~\eqref{eq:intro-herglotz} and yielding \(F_e(a, \nu) \to D_e(a)/K\) as \(\nu \downarrow 0\) by dominated convergence.
\end{proof}

\subsection{Ward inequality and directional Drude bounds}\label{subsec:ward}

To obtain strictly positive lower bounds on \(D_e(a)/K\), we pair the local spectral compression with the Gaussian susceptibility inequality supplied by bond-centered reflection positivity~\cite{dls1978,fils1978} for \(-1/2 \le j \le 0\). Let \(\Delta\) denote the nonnegative lattice Laplacian on \(\Z^2\), \((\Delta f)(x) = \sum_{y \sim x} (f(x) - f(y))\). For any real symmetric \(3\times 3\) matrix \(A\) and finitely supported real profile \(f\), define the source \(X_f := \sum_x (\Delta f)(x) A_x\) and density probe \(F_f := \sum_x f(x) S_x\) (\(S = a\cdot \mathbf S\)).

\begin{lemma}[Fixed-frequency Ward inequality]\label{lem:ward}
For every \(\omega \in \Min(j,1)\) (\(-1/2 \le j < 0\)), every unit spatial direction \(e \in S^1\), every \(a \in \R^3\), every real symmetric \(3\times 3\) matrix \(A\), and every \(\nu > 0\),
\begin{equation}\label{eq:ward}
  F_e(a, \nu) \ge 2\,\omega(\ii [S_0, A_0]) - \norm{A}_F^2,
\end{equation}
where \(\norm{A}_F^2 = \tr(A^2)\) is the squared Frobenius norm.
\end{lemma}

\begin{proof}[Proof overview]
On a finite domain \(D\) containing the support of \(f\) and its neighbors, minimizing the quadratic form of the compressed spectrum against \(X_f\) combined with the first-moment Gaussian domination bound (derived from bond-centered torus reflection positivity via weak two-outcome local measurements) gives, after averaging the cosine and sine profiles over \(W_L\) and sending \(D \uparrow \Z^2\),
\[
  R_{L,q}(\nu) \ge \frac{\bigl(2\omega(\ii[S_0, A_0]) - \norm{A}_F^2\bigr)\,\widehat{\Delta\delta_0}_L(q)
    - \widehat{\Delta^2 c_1(A,A)}_L(q)/\nu^2}{q^2},
\]
where hats denote window-overlap-weighted Fourier sums. As \(L \to \infty\), the discrete Laplacian symbol converges to \(\lambda(q) = 2\sum_{r=1}^2 (1 - \cos(q e_r))\), which satisfies \(\lambda(q)/q^2 \to \abs{e}^2 = 1\) and \(\lambda(q)^2/q^2 \to 0\) as \(q \downarrow 0\) at fixed \(\nu > 0\). Taking \(L \to \infty\) and \(q \downarrow 0\) annihilates the \(1/\nu^2\) correction and yields~\eqref{eq:ward}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-transport}(2)--(3)]
For any extreme uniaxial component \((\eta, R(p,n))\) in the spatial-average decomposition of Section~\ref{subsec:order-law} (with \(\eta \in \Min(j,1)\) having one-site density matrix \(R(p,n) = (1-p)\Id/3 + p\,n n^{\mathsf T}\)), set \(m := a \times n \in \R^3\) and choose the real symmetric test matrix \(A := p\,(m n^{\mathsf T} + n m^{\mathsf T})\). Using~\eqref{eq:spin-def}, a direct computation shows
\[
  \eta(\ii[S_0, A_0]) = \norm{A}_F^2 = 2 p^2 \abs{a \times n}^2,
\]
including when \(m = 0\). Hence Lemma~\ref{lem:ward} yields \(F_e^{(\eta)}(a,\nu) \ge 2 p^2 \abs{a\times n}^2\) for every \(\nu > 0\). At fixed \(\nu > 0\), every upper polynomial approximation to the Stieltjes kernel is continuous and affine in the state moments, and the directional gain \(2\int p^2 \abs{a\times n}^2\,d\mu\) itself evaluates to a continuous affine functional of the sequential joint moment table \(M_U(\omega; \emptyset, \cdot)\) (identical across all representing laws \(\mu\)). Passing to the closed convex hull of extreme components therefore transfers the bound to arbitrary \(\omega \in \Min(j,1)\) and every representing law \(\mu\):
\[
  F_e(a,\nu) \ge 2 \int_{\mathcal A} p^2 \abs{a \times n}^2\, d\mu(p,n)
  \qquad (\nu > 0).
\]
Sending \(\nu \downarrow 0\) via Theorem~\ref{thm:optical}(3) proves \(D_e(a)/K \ge 2\int p^2 \abs{a\times n}^2\,d\mu\).

Summing over the three standard spin axes \(e_0, e_1, e_2\) uses \(\sum_{i=0}^2 \abs{e_i \times n}^2 = 2\) and~\eqref{eq:bragg-p2} to give
\[
  \sum_{i=0}^{2} \frac{D_e(e_i)}{K} \ge 4\int_{\mathcal A} p^2\,d\mu = \frac{3}{2}\,\btens(\omega) = 30\,b_A(\omega).
\]
If \(\omega\) is spin-rotation invariant, for any unit \(a \in S^2\) a Householder orthogonal matrix \(R\) mapping \(e_0\) to \(a\) leaves \(\omega\) invariant and transports \(\mu\) to a representing law of the same moments, so all three coordinate axes share the same lower bound, yielding \(D_e(a)/K \ge 10\,b_A(\omega)\).

Finally, drop spin-rotation invariance and fix arbitrary unit spin vectors \(a, b \in S^2\) and independently chosen (possibly parallel or equal) unit spatial directions \(e, f \in S^1\). For any \(n \in S^2\), set \(x := a\cdot n\), \(y := b\cdot n\), \(d := a\cdot b\), and \(t := 1 + \abs{d} > 0\). Since \(2 x y d \le (x^2 + y^2)\abs{d}\), expanding the nonnegative square gives
\[
  0 \le \norm{x a + y b - t n}^2 = x^2 + y^2 + t^2 + 2 x y d - 2t(x^2 + y^2) \le t\bigl(t - x^2 - y^2\bigr),
\]
whence \(x^2 + y^2 \le 1 + \abs{d}\) and therefore \(\abs{a \times n}^2 + \abs{b \times n}^2 = 2 - x^2 - y^2 \ge 1 - \abs{a\cdot b}\). Integrating against any representing law \(\mu\) and invoking~\eqref{eq:bragg-p2} yields
\[
  \frac{D_e(a) + D_f(b)}{K}
  \ge 2(1 - \abs{a\cdot b})\int_{\mathcal A} p^2\,d\mu
  = 15\,b_A(\omega)\,(1 - \abs{a\cdot b}),
\]
completing the proof of Theorem~\ref{thm:main-transport}.
\end{proof}

\section{Quantitative Dipolar Decay in Real Space}\label{sec:decay}

We now prove Theorem~\ref{thm:main-decay}, establishing explicit \(O(1/r)\) pointwise upper bounds on all two-point spin-dipole correlations for \(K > 0\), \(-1/2 \le J/K < 0\), and every \(\omega \in \Bulk(J,K) \cup \Min(J,K)\) without assuming spin-rotation invariance, reflection symmetry, or quadrupolar long-range order. Rescaling to \(K = 1\), put \(u := -J/K \in (0, 1/2]\) and write \(g_{xy} := u\,T_{xy} + (1 - u)\,P_{xy}\) for the off-constant bond gain and \(D(x) := -\re\,\omega(\mathbf S_0 \cdot \mathbf S_x)\).

\subsection{Infinite-volume bond reflection}\label{subsec:inf-rp}

Let \(\theta : \Z^2 \to \Z^2\) be reflection across the vertical bond-bisecting line \(x_1 = -1/2\), given by \(\theta(x_1, x_2) = (-1 - x_1, x_2)\). Because an arbitrary \(\omega \in \Min(-u, 1)\) is neither assumed to be a limit of finite-torus ground states nor assumed to be reflection-invariant, we transfer bond reflection positivity directly to infinite-volume energy-density minimizers via a site-weighted capacity bound and positive block completion.

\begin{proposition}[Infinite-volume bond reflection inequality]\label{prop:inf-rp}
For every \(u \in [0, 1/2]\), every \(\omega \in \Min(-u, 1)\), and any two local real-linear combinations \(F, G\) of matrix-unit words supported strictly in the right half-plane \(\{x \in \Z^2 : x_1 \ge 0\}\),
\begin{equation}\label{eq:inf-rp}
  2\,\re\,\omega(F\, \theta G) \le \re\,\omega(F\, \theta F) + \re\,\omega(G\, \theta G).
\end{equation}
In particular, for all integers \(i, j \ge 0\) and \(z \in \Z\),
\begin{equation}\label{eq:D-convex}
  2\abs{D(i + j + 1, z)} \le D(2i + 1, 0) + D(2j + 1, 0),
\end{equation}
and consequently \(\abs{D(r, z)} \le D(d, 0)\) for every odd integer \(d\) with \(1 \le d \le r\).
\end{proposition}

\begin{proof}[Proof overview]
The argument proceeds in four steps.

\emph{Step 1: Site-weighted total energy bound.} Let \(e := \sup_{\eta \in \TI} \sum_{b=1}^2 \eta(g_{0, \hat b})\) be the maximal off-constant gain density, and let \(e_L\) denote the corresponding reduced maximal off-constant gain per site on the finite even torus \(\Lambda_L\). On \(\Lambda_L\), given site weights \(f_x\) drawn from a finite value set and an auxiliary gradient penalty \(\delta \sum_{\langle xy\rangle} (f_x - f_y)^2\) (\(\delta > 0\)), reflection across any bond-bisecting plane splits the weighted gain and shows that any minimizer of \(e_L \sum_x f_x^2 - \sum_{\langle xy\rangle} f_x f_y \langle g_{xy}\rangle_\psi + \delta \sum (f_x - f_y)^2\) must have constant weights \(f_x\) and hence nonnegative value. Sending \(\delta \downarrow 0\) and embedding any finite weighted region inside growing even tori with zero exterior weights gives
\begin{equation}\label{eq:site-weight}
  \sum_{\langle xy\rangle} f_x f_y \langle g_{xy}\rangle_\psi \le e \sum_x f_x^2
\end{equation}
for every finite real weight function \(f\) and every normalized wavefunction \(\psi\).

\emph{Step 2: Dyadic capacity cutoffs and pure-vector selection.} Define the mirror-symmetric radius \(r_\theta(x) := \max(x_1, -1 - x_1, \abs{x_2})\). Let \(h_s(x)\) interpolate linearly from \(1\) on \(r_\theta(x) \le s\) to \(0\) on \(r_\theta(x) \ge 2s\), and average \(n + 1\) disjoint dyadic shells \(f_n := (n+1)^{-1} \sum_{k=0}^n h_{(n+1) 2^k}\). Because distinct shells have disjoint gradient supports, the discrete Dirichlet energy obeys \(\sum_x (f_n(x + \hat b) - f_n(x))^2 \le 49/(n+1)\) in each lattice direction. By translation invariance and energy minimality of \(\omega \in \Min(-u, 1)\), applying~\eqref{eq:site-weight} expresses the unnormalized gain deficit \(D_n(\omega) := e \sum_x f_n(x)^2 - \sum_{\langle xy\rangle} f_n(x) f_n(y) \omega(g_{xy})\) directly through this Dirichlet energy, so \(D_n(\omega) \to 0\) without dividing by volume. Let \(F_n(\phi) := 2\,\re\,\phi(F\,\theta G) - \re\,\phi(F\,\theta F) - \re\,\phi(G\,\theta G)\) denote the reflection-violation functional evaluated on the finite restriction of \(\phi\). If \(F_n(\omega) \ge c > 0\), maximizing \((\sqrt{\abs{D_n(\omega)}} + (n+1)^{-1}) F_n - D_n\) over pure components of the finite restriction produces a sequence of normalized pure vectors \(\psi_n\) with \(D_n(\psi_n) \to 0\) whose violation \(F_n(\psi_n)\) stays above \(c/2\).

\emph{Step 3: Doubled half-space kernel and Jordan boundary propagation.} Reshape \(\psi_n\) as a matrix \(Z\) indexing left-half and right-half spin configurations. On the doubled block space, set \(a := e \sum_x f_n(x)^2\), let \(H\) be the weighted internal half-plane gain, and let \(C_{j,a}^\pm := E_{(0,j)}^a \pm (E_{(0,j)}^a)^{\mathsf T}\) be the symmetric and antisymmetric boundary operators across the mirror cut, whose bond weights are \(f_x^2/4\) and \((1-2u)f_x^2/4 \ge 0\). The unnormalized deficit is a nonnegative symmetric quadratic form \(q(Z, Z) = [a Z - H Z - Z H^\dagger - \sum_i w_i C_i Z C_i^\dagger, Z]\) with respect to \([X,Y] = \re\,\Tr(X Y^\dagger)\). Forming the positive block completion
\[
  X := \begin{pmatrix} (Z Z^\dagger)^{1/2} & Z \\ Z^\dagger & (Z^\dagger Z)^{1/2} \end{pmatrix} \ge 0,
  \qquad
  S := \mathrm{diag}(1, -1),
\]
satisfies \([X,X] = 4[Z,Z]\) and \(q(X,X) \le 4 q(Z,Z) \to 0\). Call a sequence of local operators \(A\) \emph{null} if \(d(A,A) := [A X A^\dagger, X] \to 0\) (clearly \(S\) is null, whereas the identity satisfies \(d(\Id, \Id) = 4\)), and call \(A\) \emph{admissible} if it is uniformly bounded, interacts with only finitely many boundary terms, and preserves uniform boundedness of the excitation form \(q(\cdot,\cdot)\). For any admissible null \(A\), the operator \(Y = A X A^\dagger \ge 0\) has uniformly bounded \(q(Y,Y)\); taking the orthogonal Jordan decomposition \(X - tY = P - Q\) (\(PQ = 0\), \(t > 0\)) bounds \(2 w_i [C_i Q C_i^\dagger, P] \le 2 q(X,X) + 2 t^2 q(Y,Y)\) while \([X - P, X - P] \le t [X,Y] \to 0\). Taking the sequence limit at fixed \(t\) (using the uniform bound on \(q(Y,Y)\)) and then sending \(t \downarrow 0\) shows that \(C_i A\) is null whenever \(w_i\) stabilizes to a positive constant. Combining this with stability of nullity-preserving left multiplication under internal commutators \([H, \cdot]\) (via Cauchy--Schwarz on \(q\)) and the algebraic generation identity
\[
  \sum_{k=0}^{2} E_{kp}\, [g_{xy}, E_{qq}(x)]\, E_{qk} = \Id_x \otimes \bigl((1-u) E_{pq}(y) + u E_{qp}(y)\bigr)
  \qquad (p \neq q),
\]
which avoids dividing by \(1 - 2u\) and thus holds up to \(u = 1/2\), propagates the left-multiplication property (within the admissible local polynomial algebra generated by the matrix units and the marker \(S\), which satisfies the needed adjoint and commutator controls) column by column from the mirror boundary across the right-half-plane local algebra. In particular, because the marker \(S\) is null, \(\mathrm{diag}(B, B) S\) is null for every right-half-plane local operator \(B\). Testing \(\mathrm{diag}(B, B) S\) against \(\mathrm{diag}(A, 0)\) forces the left--right correlations of \(Z\) to approach those of the Hermitian positive-semidefinite square root \((Z Z^\dagger)^{1/2}\), contradicting the \(c/2\) violation and proving~\eqref{eq:inf-rp}.

\emph{Step 4: Monotonicity along the axis.} The following axis comparison parallels the site-monotonicity inequalities for reflection-positive measures established by Lees and Taggi~\cite{leestaggi2021}, applied here after first transferring bond reflection positivity to arbitrary translation-invariant minimizers. Applying~\eqref{eq:inf-rp} to the real antisymmetric spin operators \(F = \ii S_{(i,z)}^a\) and \(G = \pm \ii S_{(j,0)}^a\) (where multiplying both factors by \(\ii\) produces admissible real-linear combinations of matrix-unit words and supplies the minus sign in \(D\)), summing over \(a \in \{0,1,2\}\), and using the inversion symmetry \(D(-x) = D(x)\) from translation invariance yields~\eqref{eq:D-convex}. Setting \(a_i := D(2i+1, 0)\), inequality~\eqref{eq:D-convex} with \(z = 0\) implies \(2 a_{i+1} \le a_i + a_{i+2}\), so the bounded sequence \(a_i\) is convex and therefore nonincreasing; taking \(i = j\) or \(i + j + 1 = r\) gives \(\abs{D(r,z)} \le D(d,0)\) for all odd \(1 \le d \le r\).
\end{proof}

\subsection{Finite-speed propagation and low-pass filtering}\label{subsec:propagation}

To convert the axis domination \(\abs{D(r,z)} \le D(d,0)\) into an \(O(1/r)\) decay bound, we estimate correlations between two widely separated horizontal line segments using finite-time Lieb--Robinson-type propagation~\cite{lr1972} coupled with a finite-cutoff sine low-pass filter on the local excitation compressions of Section~\ref{subsec:compression} (in the spirit of locality-based spectral filtering~\cite{hastings2004}, but retaining the low-energy contribution without assuming a spectral gap).

Let \(B\) be a single-site self-adjoint operator with \(\norm{B}_{\mathrm{ent}} \le 2\) and operator norm \(\norm{B} \le 1\). Fix a site \(x \in \Z^2\), an \(\ell^\infty\) radius \(r \in \Nat\), the square \(F = \{y : \norm{y - x}_\infty \le r\}\), and a finite domain \(D\) containing \(F\) and all its nearest neighbors \(F^+\). Let \(B_t := e^{\ii t H_F} B_x e^{-\ii t H_F}\) be the locally evolved operator generated by the bonds \(H_F\) incident to \(F\).

\begin{lemma}[Finite propagation and finite-cutoff low-pass filter]\label{lem:lowpass}
For all \(T \ge 0\) and all \(0 \le t \le T\):
\begin{enumerate}
  \item The boundary commutator satisfies
  \begin{equation}\label{eq:trunc-bound}
    \norm{[H_D - H_F, B_t]} \le C_r(T) := 48\,(2r + 3)^2\, e^{96 T}\, 2^{-r}.
  \end{equation}
  \item Let \((E_k, a_k)\) be any local excitation compression on \(D\) (Lemma~\ref{lem:compression}). If \(y \in D\) satisfies \(\norm{y - x}_\infty > r + 1\) and the \(r\)-neighborhood of \(y\) and its neighbors also lie in \(D\), then with \(c_k(x,y) := \re(\overline{a_k(B_x)} a_k(B_y))\) and \(I(v) := \int_0^v (\sin u / u)\,du\), setting \(q := 2 + T \sum_k E_k\) and \(w_k := 1 - I(T E_k)/I(q)\) gives \(\abs{w_k} \le 3\), \(T E_k \abs{w_k} \le 4\), and
  \begin{equation}\label{eq:lowpass-bound}
    \re\,\omega(B_x B_y) = \sum_k c_k(x,y) \le \sum_k w_k\, c_k(x,y) + 4 T\, C_r(T).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof overview]
For (1), each off-constant bond interaction \(A_i = -g_i\) (matching the off-constant bond term \(h_{x,b}\) of Section~\ref{sec:transport} at \(K = 1\)) has operator norm at most \(3\) (since \(T^2 = \Id\) and \(P^2 = 3P\)) and overlaps at most \(8\) other bonds. Writing \(K_i := H_F - \sum_{j \in \mathcal E(F),\, j \cap i \neq \emptyset} A_j\) so \([A_i, K_i] = 0\), differentiating \(e^{-\ii t K_i} [A_i, B_t] e^{\ii t K_i}\) and weighting each bond \(i\) by \(2^{d_i}\) (where \(d_i\) is the \(\ell^\infty\) distance from \(x\) to the nearer endpoint of \(i\)) yields a linear differential inequality of growth rate at most \(2 \cdot 3 \cdot 8 \cdot 2 = 96\). Gr\"onwall's inequality gives \(\norm{[A_i, B_t]} \le 12\, e^{96 t}\, 2^{-d_i}\). Because every bond outside \(\mathcal E(F^+)\) is disjoint from the support of \(B_t\) and commutes with \(B_t\) identically, only the boundary bonds in \(\mathcal E(F^+) \setminus \mathcal E(F)\) survive in \([H_D - H_F, B_t]\); these satisfy \(d_i \ge r\) and number at most \(4(2r+3)^2\), yielding~\eqref{eq:trunc-bound}.

For (2), differentiating \(\sum_k \overline{a_k(B_y)} e^{\ii(t-s) E_k} a_k(B_s)\) in \(s \in [0,t]\) uses \(a_k(\delta_D B_s) = E_k a_k(B_s)\) to bound the derivative by \(\norm{B_y}\, C_r(T) \le C_r(T)\). Since \(B_y\) commutes with \(B_t\) (their supports are disjoint), the \(s = t\) endpoint is real; symmetrizing \(x \leftrightarrow y\) yields \(\abs{\sum_k \sin(t E_k) c_k(x,y)} \le 2 C_r(T) t\). Dividing by \(t\), integrating over \(t \in [0, T]\), and normalizing by \(I(q)\) (using \(I(2) \ge 14/9\) and \(\abs{I(q) - I(v)} \le 2/v\) for \(0 < v \le q\), which give \(I(q) \ge 1/2\), \(\abs{w_k} \le 3\), and \(T E_k \abs{w_k} \le 4\)) produces~\eqref{eq:lowpass-bound} without taking an improper integral or exchanging it with the volume limit.
\end{proof}

\subsection{Rectangular variances and pairwise site counting}\label{subsec:counting}

Now specialize to real symmetric single-site operators \(A\) satisfying \(\tr(A^2) = 2\), \(\norm{A}_{\mathrm{ent}} \le 2\), and \(\norm{A} \le 1\) (such as the off-diagonal color flips \(X_{ij} := E_{ij} + E_{ji}\) for \(i \neq j\)). On a finite domain \(D\) with compression \((E_k, a_k)\) and any nonempty subset \(F \subseteq D\), set \(u_F := \sum_{x \in F} a(A_x) \in \C^{n_D}\) and \(V(F) := \norm{u_F}_2^2 / \abs{F}^2 = \abs{F}^{-2} \sum_{x,y \in F} \re\,\omega(A_x A_y)\).

\begin{lemma}[Rectangular variance doubling and separated segment sums]\label{lem:segments}
Let \(\omega \in \Min(j,1)\) (\(-1/2 \le j \le 0\)) and let \(A\) satisfy the conditions above.
\begin{enumerate}
  \item For any fixed finite bond set \(s\) and \(\varepsilon > 0\), on all sufficiently large domains \(D\) and all vectors \(f \in \C^{n_D}\), setting \(P_x := \re\langle a(A_x), f\rangle\),
  \begin{equation}\label{eq:grad-dual}
    \sum_{e \in s} \abs{\nabla_e P}^2 \le \sum_k E_k \abs{f_k}^2 + \varepsilon \norm{f}_2^2.
  \end{equation}
  \item If the square-window variance satisfies \(V(W_n) \to 0\) as \(n \to \infty\), then \(V(w \times w) \le 21/(2w)\) for all \(w \ge 1\), and \(V(32k \times k) \le 28/(32k)\) for all \(k \ge 1\).
  \item Under the same vanishing-variance hypothesis, fix \(k \ge 4\), set \(L := 32k\), and let \(I := \{0,\dots,L-1\} \times \{0\}\) and \(I' := I + (3L, 0)\) be two horizontal segments of length \(L\) separated by distance \(2L + 1\). Then
  \begin{equation}\label{eq:sep-bound}
    \sum_{x \in I} \sum_{y \in I'} \re\,\omega(A_x A_y) \le 178\, L.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof overview]
For (1), finite-domain Gaussian domination on \(D\) gives \(\sum_e (2\nabla_e v\,\nabla_e P - \abs{\nabla_e v}^2) \le \sum_k E_k \abs{f_k}^2\) for any real test field \(v\) supported on a finite set \(F\) whose neighbor closure satisfies \(F^+ \subseteq D\). Taking \(D\) large enough to contain the support of a dyadic capacity cutoff \(\chi\) (equal to \(1\) on \(s\), with total Dirichlet energy \(\le 98/(n+1) \le \varepsilon/4\)) and all its nearest neighbors, setting \(v = \chi^2 P\) controls the cutoff error via \(\abs{(1-a^2)P_x - (1-b^2)P_y}^2 \le \abs{P_x - P_y}^2 + 4\norm{f}_2^2 (a - b)^2\), yielding~\eqref{eq:grad-dual}.

For (2), on any finite domain \(D\) containing \(F\), \(F + \ell e_j\), and the connecting translates, direct bond counting gives \(\sum_k E_k \abs{(u_F)_k}^2 \le 48 \abs{F}\). Applying~\eqref{eq:grad-dual} to \(f = u_F - u_{F + \ell e_j}\) by telescoping each site across \(\ell\) lattice steps yields \(m^2 \le \ell^2 \abs{F}(192 \abs{F} + \varepsilon m)\) for \(m = \norm{f}_2^2\); choosing \(\varepsilon = 1/(4(\ell+1))\) forces \(m \le 14 \ell \abs{F}\). By the parallelogram law on disjoint translates, \(V(F) \le V(F \cup (F + \ell e_j)) + \frac{7\ell}{2\abs{F}}\). Doubling a \(w \times w\) square horizontally and vertically shows that \(V(w \times w) - 21/(2w)\) is nondecreasing under \(w \mapsto 2w\); since \(V(W_n) \to 0\), \(V(w \times w) \le 21/(2w)\). Applying five vertical doublings from a \(32k \times k\) rectangle to a \(32k \times 32k\) square yields \(V(32k \times k) \le 28/(32k)\).

For (3), thicken \(I\) upward to the \(L \times k\) rectangle \(B\) and put \(v := u_I - u_B/k\). Summing vertical differences across the \(k\) rows and invoking~\eqref{eq:grad-dual} gives \(\re\langle v, f\rangle^2 \le L k \sum_{e \in s} \abs{\nabla_e P}^2\). Choose the low-pass filter of Lemma~\ref{lem:lowpass}(2) with \(T = L/128\) and \(r = 2L - 1\), define \(m(u) := \sum_k \abs{w_k} \abs{u_k}^2\), and test~\eqref{eq:grad-dual} with \(f_k = \abs{w_k} v_k\) and \(\varepsilon = 1/L\). Because \(L \sum_k E_k \abs{f_k}^2 + \norm{f}_2^2 \le (128 \cdot 4 + 3)\, m(v) = 515\, m(v)\), we obtain \(m(v)^2 \le 515 k\, m(v)\), i.e.\ \(m(v) \le 515 k\). Meanwhile \(m(u_B/k) \le 3 L^2 V(B) \le 84 L\), so \(m(u_I) \le 3 m(v) + \frac{3}{2} m(u_B/k) \le (1545/32 + 126) L < 177 L\). For \(L = 32k \ge 128\), an inductive check gives \(100 L^4 3^L \le 4^L\) and hence \(4 T C_{2L-1}(T) \le 1/L\). Summing~\eqref{eq:lowpass-bound} over all \((x, y) \in I \times I'\) and using Cauchy--Schwarz yields \(\sum_{x \in I, y \in I'} \re\,\omega(A_x A_y) \le \frac{1}{2}(m(u_I) + m(u_{I'})) + L^2 (1/L) \le 178 L\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-decay}]
Let \(\eta\) be an extreme point of the compact convex face \(\Min(j,1)\). Conditioning on remote Hermitian involutions (as in Section~\ref{subsec:order-law}) preserves \(\Min(j,1)\) and must therefore be trivial at \(\eta\), so every spatial average factorizes against local words and the one-site density matrix of \(\eta\) is real symmetric. Choose a real orthogonal matrix \(R\) diagonalizing this one-site density matrix, and set \(\eta' := R\cdot\eta \in \Min(j,1)\); both energy minimality and the scalar spin dot product are preserved, while every off-diagonal matrix \(X_{ab} = E_{ab} + E_{ba}\) (\(a < b\)) has vanishing one-site expectation and hence vanishing square-average variance \(V(W_n) \to 0\).

Because both two-site swap expectations \(\re\,\eta'(E_{ab}(x) E_{ba}(y))\) and two-site singlet expectations \(\re\,\eta'(E_{ab}(x) E_{ab}(y))\) are nonnegative for \(x \neq y\) over \(-1 < j < 0\), expanding \(D(y-x) = -\re\,\eta'(\mathbf S_x \cdot \mathbf S_y)\) yields the pointwise majorant
\begin{equation}\label{eq:majorant}
  \abs{D(y - x)} \le B(x,y) := \sum_{0 \le a < b \le 2} \re\,\eta'(X_{ab}(x) X_{ab}(y))
  \qquad (x \neq y).
\end{equation}
For \(r \ge 512\), set \(k := \lfloor r/128 \rfloor \ge 4\) and \(L := 32k\) (which is even and satisfies \(4L \le r \le 5L\)). Summing~\eqref{eq:sep-bound} over the three pairs \(a < b\) gives \(\sum_{x \in I, y \in I'} B(x,y) \le 3 \cdot 178 L = 534 L\). On the other hand, for each \(x \in I\) and each adjacent pair \(\{y_j, y_{j+1}\} \subset I'\), the horizontal displacements \(y_j - x\) and \(y_{j+1} - x\) are consecutive integers bounded above by \(4L - 1 < r\), so exactly one of them is odd; by Proposition~\ref{prop:inf-rp} and~\eqref{eq:majorant}, that site satisfies \(B(x, y) \ge \abs{D(r, z)}\) while the other satisfies \(B(x, y) \ge 0\). Summing over all \(L\) choices of \(x \in I\) and \(L/2\) disjoint adjacent pairs on \(I'\) yields
\[
  L^2 \abs{D(r, z)} \le 2 \sum_{x \in I} \sum_{y \in I'} B(x,y) \le 1068 L,
\]
and since \(r \le 5L\), we obtain \(\abs{D(r, z)} \le 5340/r\). For \(1 \le r < 512\), the elementary operator bound \((\mathbf S_0 \cdot \mathbf S_x)^2 = \Id + P_{0x}\) (\(\norm{P_{0x}} = 3\)) gives \(\abs{D(x)} \le 2 < 5340/r\). Since \(D(x)\) is continuous and real-linear in the state, the Krein--Milman theorem extends \(\abs{D(r, z)} \le \min(2, 5340/r)\) to all \(\omega \in \Min(j,1)\); reflection \(x \mapsto -x\) and axis exchange \((x_1, x_2) \mapsto (x_2, x_1)\) yield \(\abs{\omega(\mathbf S_0 \cdot \mathbf S_x)} \le \min(2, 5340/\norm{x}_\infty)\) for all \(\norm{x}_\infty \ge 1\).

Finally, for arbitrary unit vectors \(a, b \in S^2\) and \(\norm{x}_\infty = r \ge 2\), apply Proposition~\ref{prop:inf-rp} with crossed coefficients to the real antisymmetric operators \(F_{kl} = b_l (\ii S_x^k)\) and \(G_{kl} = \pm a_k (\ii S_y^l)\) in the right half-plane and sum over \(k, l \in \{0,1,2\}\). Because \(\sum_l b_l^2 = \sum_k a_k^2 = 1\), the diagonal sums collapse exactly to the full spin-dot traces \(D(\theta x - x)\) and \(D(\theta y - y)\) without requiring isotropy, yielding
\begin{equation}\label{eq:dir-rp}
  2\,\abs{\omega((a\cdot \mathbf S)_x (b\cdot \mathbf S)_{\theta y})}
  \le D(\theta x - x) + D(\theta y - y)
\end{equation}
for all \(x, y\) in the right half-plane. Placing the vertical mirror between \(0\) and \((-r, z)\) via \(x = (\lfloor (r-1)/2\rfloor, 0)\) and \(y = (\lfloor r/2\rfloor, z)\) gives \(\theta y - x = (-r, z)\) while both \(\norm{\theta x - x}_\infty\) and \(\norm{\theta y - y}_\infty\) are at least \(r - 1\). For \(r > 35\), \(5340/(r-1) \le 5500/r\); for \(2 \le r \le 35\), the trivial bound \(2 \le 5500/r\) suffices. Sign reversal, site/vector exchange, and coordinate swap complete the proof of~\eqref{eq:intro-decay}.
\end{proof}

\section{Time-Zero Random Loops and Macroscopic Occupation}\label{sec:loops}

We turn to the stochastic loop geometry of the Hamiltonian~\eqref{eq:intro-H} over \(K > 0\) and \(-1/2 \le J/K < 0\), proving Theorem~\ref{thm:main-loops}.

\subsection{Random-loop expansion and zero-temperature cooling}\label{subsec:loop-exp}

We use the spin-\(1\) random-loop representation of Ueltschi~\cite{ueltschi2013}, combining the interchange and singlet-pairing constructions of~\cite{toth1993,an1994}. On a nonempty finite simple graph \((X, E)\) with \(N = \abs{X} \ge 1\) sites, each bond event \(e = (b, \sigma) \in E \times \{\mathrm{swap}, \mathrm{bar}\}\) carries a nonnegative intensity \(r(e) = -J > 0\) for a swap and \(r(e) = K + J > 0\) for a double-bar. Writing \(v(e)\) for the corresponding bond matrix (\(T_b\) for a swap, \(P_b\) for a double-bar), the shifted drive operator \(G := \sum_e r(e) v(e)\) satisfies \(G = -H_E - K \abs{E}\Id\), so \(e^{\beta G} = e^{-\beta K\abs{E}} e^{-\beta H_E}\) defines the exact Gibbs state with identical numerator and denominator normalization factors.

Expanding \(e^{\beta G} = \sum_{n=0}^{\infty} \frac{\beta^n}{n!} G^n\) yields a sum over finite histories \(w = (e_1, \dots, e_n)\) of \(n\) ordered bond events on \(n + 1\) vertical time layers \(\{0, \dots, n\} \times X\), closed periodically by joining \((0, x)\) to \((n, x)\) at every site \(x \in X\). At step \(t \in \{0, \dots, n-1\}\), uninvolved sites propagate straight from \((t, x)\) to \((t+1, x)\); a swap crosses \((t, u) \leftrightarrow (t+1, v)\) and \((t, v) \leftrightarrow (t+1, u)\); and a double-bar joins \((t, u) \leftrightarrow (t, v)\) on the lower layer and \((t+1, u) \leftrightarrow (t+1, v)\) on the upper layer. Let \(\mathcal L(w)\) be the finite set of equivalence classes (loops) generated by these arcs, and for each loop \(\gamma \in \mathcal L(w)\) define its time-zero site fraction
\begin{equation}\label{eq:z-frac}
  z_\gamma(w) := \frac{1}{N} \abs{\{x \in X : [(0, x)] = \gamma\}},
  \qquad
  \sum_{\gamma \in \mathcal L(w)} z_\gamma(w) = 1.
\end{equation}
The unnormalized weight of history \(w\) is \(\frac{\beta^n}{n!} (\prod_{t=1}^n r(w_t))\, 3^{\abs{\mathcal L(w)}}\), where the factor \(3^{\abs{\mathcal L(w)}}\) counts independent uniform colorings \(\{0,1,2\}\) of every loop (including loops that do not intersect the time-zero slice). For \(q \in \{0, 2, 3\}\), let \(\mathcal Z_\beta := \sum_{n=0}^{\infty} \frac{\beta^n}{n!} \sum_w (\prod_t r(w_t)) 3^{\abs{\mathcal L(w)}} = \Tr(e^{\beta G}) > 0\) be the partition function, and set
\begin{equation}\label{eq:occ-def}
  \E_\beta\!\left[\sum_{\gamma \in \mathcal L} z_\gamma^q\right]
  := \frac{1}{\mathcal Z_\beta} \sum_{n=0}^{\infty} \frac{\beta^n}{n!}
     \sum_{w} \Bigl(\prod_{t=1}^{n} r(w_t)\Bigr) 3^{\abs{\mathcal L(w)}}
       \sum_{\gamma \in \mathcal L(w)} z_\gamma(w)^q
  \qquad (q \in \{2, 3\}).
\end{equation}

Let \(Z := N^{-1} \sum_{x \in X} (E_{00}(x) - \Id/3)\) be the centered color-\(0\) density. Because distinct loops carry independent uniform colors with \(\E[\mathbf 1_{c = 0} - 1/3] = 0\), \(\E[(\mathbf 1_{c = 0} - 1/3)^2] = 2/9\), and \(\E[(\mathbf 1_{c = 0} - 1/3)^3] = 2/27\), all cross-loop products vanish at orders \(2\) and \(3\), giving the exact finite-volume identities (which also follow from differentiating the finite-volume loop-color characteristic function of~\cite{caci2023})
\begin{equation}\label{eq:Z-moments}
  \langle Z^2 \rangle_\beta = \frac{2}{9}\, \E_\beta\!\left[\sum_\gamma z_\gamma^2\right],
  \qquad
  \langle Z^3 \rangle_\beta = \frac{2}{27}\, \E_\beta\!\left[\sum_\gamma z_\gamma^3\right].
\end{equation}
On each fixed periodic torus \(\Lambda_M\) of side \(M + 3\), sending \(\beta \to \infty\) projects the Gibbs state onto the normalized trace over the exact ground eigenspace of \(H_{\Lambda_M}\) (with no assumption of ground-state uniqueness). This cooled state \(\rho_M\) is a valid finite-volume ground state invariant under all real orthogonal \(3 \times 3\) spin rotations, and by~\eqref{eq:Z-moments} the loop moments converge as \(\beta \to \infty\) to finite limits \(m_q(M) := \lim_{\beta\to\infty} \E_{M,\beta}[\sum_\gamma z_\gamma^q]\) (\(q \in \{2, 3\}\)). Passing to any locally converging subsequence along diverging even side lengths \(L_n + 3\) yields a bulk limit \(\omega \in \Bulk(J,K) \subset \Min(J,K)\) that inherits spin-rotation invariance.

\subsection{Uniform window comparison and weighted angular quadrature}\label{subsec:angular}

Local word convergence \(\rho_{L_n} \to \omega\) does not by itself imply convergence of global torus averages \(\rho_{L_n}(Z^q)\), because \(Z\) averages over the entire torus of diverging side \(L_n + 3\). We bridge the full-torus average to a fixed-size square window uniformly in torus size using finite-volume Gaussian domination, and then evaluate the isotropic angular integral algebraically via a weighted thirteen-ray angular quadrature rule (the antipodally reduced form of a classical degree-seven spherical cubature formula in three dimensions~\cite{hinrichsnovak2007}).

\begin{lemma}[Uniform window comparison and exact thirteen-ray quadrature]\label{lem:angular}
Let \(K > 0\), \(-1/2 \le J/K < 0\), and let \(L_n + 3\) be a diverging sequence of even torus sizes along which \(\rho_{L_n}\) converges locally to \(\omega \in \Min(J,K)\).
\begin{enumerate}
  \item For every finite-volume ground state \(m\) on an even torus \(\Lambda_M\), every square window size \(3 \le s = m_0 + 3 \le M + 3\), and every product \(F\) of single-site projectors \(E_{00}(x)\), letting \(\overline P_M\) and \(\overline P_s\) denote the averages of \(E_{00}\) over \(\Lambda_M\) and over any translate of the \(s \times s\) square embedded in \(\Lambda_M\),
  \begin{equation}\label{eq:window-comp}
    \abs{\re\, m((\overline P_M - \overline P_s) F)} \le 4\sqrt{\frac{16\sqrt{C}}{s}},
  \end{equation}
  where \(C = 9\,C_{\mathrm{loc}}(J,K)/K\) depends only on the couplings \((J, K)\) (through the four-bond local excitation cost \(C_{\mathrm{loc}}\)), with no divisibility requirement on \(M + 3\). Consequently, for every \(q \in \Nat\) and every representing uniaxial law \(\mu\) of \(\omega\),
  \begin{equation}\label{eq:Z-limit}
    \lim_{n\to\infty} \rho_{L_n}(Z^q) = \int_{\mathcal A} \Bigl[p\Bigl(n_0^2 - \frac{1}{3}\Bigr)\Bigr]^q d\mu(p,n).
  \end{equation}
  \item Let \(\{u_r\}_{r=1}^{13} \subset S^2\) be the thirteen unit rays along the \(3\) coordinate axes \((\pm 1,0,0)\) etc. (weight \(w_r = 2/21\) each), the \(6\) face diagonals \((1,\pm 1,0)/\sqrt{2}\) etc. (weight \(w_r = 8/105\) each), and the \(4\) body diagonals \((1,\pm 1,\pm 1)/\sqrt{3}\) (weight \(w_r = 9/140\) each), so \(\sum_{r=1}^{13} w_r = 1\). Then for every \(n \in S^2\),
  \begin{equation}\label{eq:13ray}
    \sum_{r=1}^{13} w_r \Bigl((u_r \cdot n)^2 - \frac{1}{3}\Bigr)^2 = \frac{4}{45},
    \qquad
    \sum_{r=1}^{13} w_r \Bigl((u_r \cdot n)^2 - \frac{1}{3}\Bigr)^3 = \frac{16}{945}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof overview]
For (1), finite-volume Gaussian domination applied to the real one-site projector \(P = E_{00}\) and \(v(x) := \re\, m(P_x F)\) bounds the discrete Dirichlet energy \(K \sum_{\langle xy\rangle} (v(x) - v(y))^2 \le \re\, m(F^\dagger (H - E_0) F)\). Taking \(F = \overline P_s\) and applying the involution \(\Id - 2P\) gives Dirichlet energy at most \(C/s^2\); Cauchy--Schwarz then bounds the squared difference between two \(s \times s\) windows displaced by at most \(4s\) in each coordinate by \(16\sqrt{C}/s\). Using commutativity of double window averages to quadruple the window side length \(s \mapsto 4s\) iteratively inside \(\Lambda_M\) (\(s \le M + 3\)), matching the torus period at the final step without divisibility assumptions, yields~\eqref{eq:window-comp} by a geometric series. Averaging~\eqref{eq:window-comp} over window shifts bounds the difference-sampled average \(s^{-4} \sum_{x, y \in W_{m_0}} \re\, m(E_{00}(y - x) F)\) (where \(W_{m_0} = \{0,\dots,m_0+2\}^2\) has cardinality \(s^2\)) against \(\overline P_{L_n}\) by the same uniform error \(4\sqrt{16\sqrt{C}/s}\). Proceeding by induction on the number of full-torus factors \(\overline P_{L_n}\) (replacing one factor at a time by the difference-sampled average while retaining the remaining full-torus powers), sending \(n \to \infty\) at fixed \(s\), and passing to the iterated expanding-ultrafilter limit of Section~\ref{subsec:order-law} yields~\eqref{eq:Z-limit}.

For (2), identities~\eqref{eq:13ray} are exact homogeneous polynomial identities in \((n_0, n_1, n_2)\) on \(n_0^2 + n_1^2 + n_2^2 = 1\). Because \(\omega\) is spin-rotation invariant, rotating \(e_0\) onto each ray \(u_r\) via a Householder matrix preserves the integral in~\eqref{eq:Z-limit}; averaging over the thirteen weights \(w_r\) replaces \((n_0^2 - 1/3)^q\) by \(4/45\) (\(q=2\)) and \(16/945\) (\(q=3\)).
\end{proof}

Dividing~\eqref{eq:13ray} by the single-loop color moments \(2/9\) and \(2/27\) from~\eqref{eq:Z-moments} immediately yields
\begin{align*}
  \lim_{n\to\infty} m_2(L_n)
    &= \frac{4/45}{2/9} \int_{\mathcal A} p^2\,d\mu
     = \frac{2}{5}\int_{\mathcal A} p^2\,d\mu = 3\,b_A(\omega),\\
  \lim_{n\to\infty} m_3(L_n)
    &= \frac{16/945}{2/27} \int_{\mathcal A} p^3\,d\mu
     = \frac{8}{35}\int_{\mathcal A} p^3\,d\mu.
\end{align*}
Note that the coefficients \(2/5\) and \(8/35\) coincide with the second and third power-sum moments of the Poisson--Dirichlet distribution \(\mathrm{PD}(3/2)\)~\cite{ueltschi2015,caci2023}, derived here directly from the microscopic model without assuming Poisson--Dirichlet statistics.
Setting \(t := (\int p^2\,d\mu)^{1/2} = \sqrt{15\,b_A(\omega)/2}\) and integrating the elementary tangent inequality \(p^3 - \frac{3}{2} t p^2 + \frac{1}{2} t^3 = (p - t)^2(p + t/2) \ge 0\) on \(p \in [0,1]\) yields \(\int p^3\,d\mu \ge (15\,b_A(\omega)/2)^{3/2}\), proving~\eqref{eq:intro-loops}. Combining \(x = 3\,b_A(\omega)\) with the isotropic transport bound \(D_e(a)/K \ge 10\,b_A(\omega)\) from Theorem~\ref{thm:main-transport}(2) directly gives \(10\,x \le 3\,D_e(a)/K\) in the same limiting state \(\omega\).

\subsection{Joint moment inequality for macroscopic loops}\label{subsec:sizebias}

Write \(M(w) := \max_{\gamma \in \mathcal L(w)} z_\gamma(w)\) for the largest time-zero loop fraction in history \(w\) on a nonempty finite graph, and recall \(P_{M,\beta}(\delta) = \Prob_{M,\beta}(M(w) \ge \delta)\). Using \(\sum_\gamma z_\gamma = 1\), every history \(w\) satisfies the single-moment inequalities
\begin{equation}\label{eq:single-dom}
  \sum_\gamma z_\gamma^{q+1} \le \delta^q + (1 - \delta^q)\,\mathbf 1_{\{M(w) \ge \delta\}}
  \qquad (q \in \{1, 2\},\ 0 < \delta < 1).
\end{equation}
However, near the right endpoint \(j = -3/8\) where \(W(0) = 1/80\), the second moment \(A = 3W/20 = 3/1600 = 0.001875\) alone can only certify \(\delta < 0.19\%\), and the third moment \(B = \frac{8}{35}(3W/8)^{3/2} \approx 7.336 \times 10^{-5}\) alone can only certify \(\delta < \sqrt{B} \approx 0.86\%\). Combining both moments simultaneously in the same finite configuration lifts the certifiable threshold ceiling to \(\frac{4}{7}\sqrt{3W/8} \approx 3.91\%\), roughly twenty times the second-moment ceiling and \(4.6\) times the third-moment ceiling:

\begin{lemma}[Pointwise joint moment inequality]\label{lem:joint-size}
On any nonempty finite graph, for every history \(w\) and every \(\delta < 1\),
\begin{equation}\label{eq:joint-size}
  \sum_{\gamma \in \mathcal L(w)} z_\gamma(w)^3 - \delta \sum_{\gamma \in \mathcal L(w)} z_\gamma(w)^2
  \le (1 - \delta)\,\mathbf 1_{\{M(w) \ge \delta\}}.
\end{equation}
\end{lemma}

\begin{proof}
If \(M(w) < \delta\), then \(z_\gamma(w) \le \delta\) for every loop \(\gamma\), so \(z_\gamma(w)^3 - \delta z_\gamma(w)^2 \le 0\) term by term and the left-hand side is at most \(0\). If \(M(w) \ge \delta\), then since every \(z_\gamma \le 1\) and \(\sum_\gamma z_\gamma = 1\), we have \(\sum_\gamma z_\gamma^3 \le \sum_\gamma z_\gamma^2 \le 1\), whence \(\sum_\gamma z_\gamma^3 - \delta \sum_\gamma z_\gamma^2 \le (1 - \delta) \sum_\gamma z_\gamma^2 \le 1 - \delta\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-loops}(2)]
Taking expectations of~\eqref{eq:single-dom} and~\eqref{eq:joint-size} under the finite-volume loop measure at any fixed \((M, \beta)\) with \(\beta \ge 0\) yields
\[
  \E_{M,\beta}\!\left[\sum_\gamma z_\gamma^{q+1}\right] \le \delta^q + (1 - \delta^q)\, P_{M,\beta}(\delta),
  \qquad
  \E_{M,\beta}\!\left[\sum_\gamma z_\gamma^3\right] - \delta\,\E_{M,\beta}\!\left[\sum_\gamma z_\gamma^2\right]
  \le (1 - \delta)\, P_{M,\beta}(\delta).
\]
Now fix \(J/K \in [-1/2, -3/8]\), where Theorem~\ref{thm:main-order}(2) guarantees \(20\,b_A(\omega) \ge W \ge 1/80\) for every \(\omega \in \Min(J,K)\). Suppose for contradiction that along an unbounded sequence of even side lengths \(L_n + 3\), the zero-temperature difference \(m_3(L_n) - \delta m_2(L_n)\) remained at most \((1 - \delta)\rho\). Extracting a locally converging subsequence \(\omega \in \Min(J,K)\) by Theorem~\ref{thm:main-loops}(1), the limits \(x = 3\,b_A(\omega) \ge 3W/20\) and \(y = \frac{8}{35}\int p^3\,d\mu \ge \frac{4}{7} x \sqrt{5x/2} \ge \frac{4}{7} x \sqrt{3W/8}\) obey
\[
  y - \delta x \ge x\left(\frac{4}{7}\sqrt{\frac{3W}{8}} - \delta\right)
  \ge \frac{3W}{20}\left(\frac{4}{7}\sqrt{\frac{3W}{8}} - \delta\right) > (1 - \delta)\rho
\]
whenever~\eqref{eq:intro-tail} holds (note that positivity of the right-hand side forces \(\frac{4}{7}\sqrt{3W/8} - \delta > 0\)), a contradiction. Thus \(m_3(M) - \delta m_2(M) > (1 - \delta)\rho\) holds for \emph{all} sufficiently large even side lengths \(M + 3\) (with no subsequence restriction), and for each such \(M\) the convergence \(\E_{M,\beta}[\sum z_\gamma^q] \to m_q(M)\) as \(\beta \to \infty\) forces \(P_{M,\beta}(\delta) > \rho\) for all sufficiently large \(\beta \ge \beta_0(M)\). The single-moment criteria follow identically from~\eqref{eq:single-dom}.

Finally, since \(W \ge 1/80\) implies \(\sqrt{3W/8} \ge \sqrt{3/640} > 17/250 = 0.068\), substituting \(\delta = 3/100\), \(\rho = 1/60000\) and \(\delta = 1/64\), \(\rho = 1/25000\) into~\eqref{eq:intro-tail} verifies both strict inequalities algebraically:
\[
  \frac{97}{100}\cdot\frac{1}{60000} < \frac{3}{1600}\left(\frac{4}{7}\cdot\frac{17}{250} - \frac{3}{100}\right),
  \qquad
  \frac{63}{64}\cdot\frac{1}{25000} < \frac{3}{1600}\left(\frac{4}{7}\cdot\frac{17}{250} - \frac{1}{64}\right),
\]
establishing~\eqref{eq:intro-large}.
\end{proof}

\section{Certified Quadrupolar Order Through \texorpdfstring{\(J/K = -3/8\)}{J/K = -3/8}}\label{sec:order}

We now prove Theorem~\ref{thm:main-order}(2)--(3), certifying the coupling-dependent quadrupolar order bound \(\btens(\omega) \ge W(s) = \frac{1}{80} + \frac{1}{4}s + \frac{7}{36}s^2\) across the closed interval \(-1/2 \le j \le -3/8\) (\(\eta = 1 + 2j \in [0, 1/4]\), \(s = 1 - 4\eta \in [0, 1]\)) together with the endpoint bounds \(457/1000\) at \(j = -1/2\) and \(631/50000\) at \(j = -3/8\).

Work in units \(K = 1\). Averaging any \(\omega \in \Min(j, 1)\) over the eight-element square point group \(D_4\) yields a \(D_4\)-invariant minimizer \(\nu \in \Min(j, 1)\) with the exact same tensor Bragg weight \(\btens(\nu) = \btens(\omega)\). In \(\nu\), let \(c\) and \(d\) denote the nearest-neighbor quadrupolar and dipolar correlation parameters so that the nearest-neighbor swap and unnormalized singlet expectations are
\begin{equation}\label{eq:cd-param}
  \nu(T_{0, e_1}) = 5c - 3d + \frac{1}{3},
  \qquad
  \nu(P_{0, e_1}) = 5c + 3d + \frac{1}{3},
\end{equation}
and the reduced bond gain is \(G(\eta) := 5c + 3\eta d\) (related to the physical per-site energy density by \(G(\eta) = -e_{j,1}(\nu)/2 - 4/3\)). Write \(B := \btens(\nu)/20 = b_A(\nu)\) and \(B_*(\eta) := W(1 - 4\eta)/20\). Our strategy is to sandwich \(G(\eta)\) between a variational lower bound from width-four strip trial states and a dual upper bound conditional on \(B \le B_*(\eta)\) that cancels all unknown stationary commutators between the two endpoints \(\eta = 0\) and \(\eta = 1/4\).

\subsection{Width-four variational strip bounds}\label{subsec:strips}

To obtain rigorous lower bounds on \(G(\eta) = 5c + 3\eta d\) without assuming transfer-matrix spectral gaps or numerical convergence, we build finite variational trial states from stacked horizontal strips of vertical width four coupled across horizontal seams by four-spin unital completely positive maps, and compare them against the finite-square energy density. The auxiliary-space construction is related to the finitely correlated states of Fannes, Nachtergaele, and Werner~\cite{fnw1992}, augmented here by an explicit reset defect that enforces exact stationarity for finite integer tensors.

Each column of a width-four strip carries four spin-\(1\) sites (\(3^4 = 81\) basis states), split into an upper pair and lower pair \(s = (s_L, s_R)\). Given a finite auxiliary index set, a symmetric integer tensor \(T_{a s b} = T_{b s a}\), and positive integers \(r_a, N\), define the reset defect matrix
\begin{equation}\label{eq:strip-reset}
  R_{bd} := N r_b \delta_{bd} - \sum_{s, a} r_a T_{a s b} T_{a s d},
  \qquad
  M := \sum_a r_a^2,
  \qquad
  Q := \sum_a r_a R_{aa}.
\end{equation}
Whenever \(R\) is symmetric and diagonally dominant (\(\sum_d \abs{R_{bd}} \le 2 R_{bb}\)) with \(M, Q > 0\), the positive column transition kernel
\begin{equation}\label{eq:strip-kernel}
  K_{a s b,\, c t d}
  := \frac{\sqrt{r_b r_d}}{N \sqrt{r_a r_c}}
     \left(T_{a s b} T_{c t d} + \mathbf 1_{s = t = 0}\, \frac{R_{ac} R_{bd}}{Q}\right)
\end{equation}
admits an explicit finite Gram factorization, preserves trace, and leaves the auxiliary weights \(r_a^2 / M\) strictly stationary at every finite strip length. Stacking independent finite horizontal strips and applying a four-spin unital completely positive seam map \(\Phi(A) = (V^{\mathsf T} A V + A_{00} R_g)/N_g\) (where \(N_g > 0\) and \(R_g = N_g \Id - V^{\mathsf T} V\) is diagonally dominant) across every seam pairing the right half-column of strip \(r\) with the left half-column of strip \(r + 1\) yields a family of valid finite-volume trial states. Averaging over the four vertical shift phases in the finite-volume energy comparison on squares of side \(L + 3\) incurs an \(O(1/L)\) boundary error; passing to \(L \to \infty\) directly in the resulting inequality produces exact rational affine lower bounds on \(5c + 3\eta d\) valid for all \(\eta \ge 0\). Three certified width-four strip constructions are summarized in Table~\ref{tab:strips}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Exact certified width-four variational strip lower bounds on the reduced bond gain \(G(\eta) = 5c + 3\eta d\) valid for all \(\eta = 1 + 2J/K \ge 0\), together with the subintervals on which each strip is applied across \(\eta \in [0, 1/4]\).}
\label{tab:strips}
\begin{tabular}{@{}lrll@{}}
\toprule
Variational strip & Aux.\ dim. & Certified lower bound on \(5c + 3\eta d\) & Active \(\eta\)-subinterval \\
\midrule
Strip~I & 33 & \((7640213987 + 1704874897\,\eta) / 10^{10}\) & \([0,\; 60049/10^6]\) \\
Strip~II & 33 & \((7630887447 + 1860192287\,\eta) / 10^{10}\) & \([60049/10^6,\; 162101/10^6]\) \\
Strip~III & 45 & \((7600907576 + 2045138068\,\eta) / 10^{10}\) & \([162101/10^6,\; 1/4]\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Signed infrared filters and lattice Green enclosures}\label{subsec:green-filter}

Let \(g(k) := (\cos k_1 + \cos k_2)/2\) and \(d\mu(k) := d^2 k/(2\pi)^2\) on the Brillouin zone \([-\pi, \pi]^2\). Define the positive singular functional
\begin{equation}\label{eq:green-func}
  \mathcal G(f)
  := \sum_{i=0}^{\infty} \int_{[-\pi,\pi]^2}
       \bigl(h_{2i} g(k)^{2i} + h_{2i+1} g(k)^{2i+1}\bigr)\, f(k)\, d\mu(k)
   = \int_{[-\pi,\pi]^2} \frac{f(k)}{\sqrt{1 - g(k)}}\, d\mu(k),
\end{equation}
where \(h_j = \binom{2j}{j}/4^j\) and pairing even and odd terms keeps the singular kernel \(h_{2i} g(k)^{2i} + h_{2i+1} g(k)^{2i+1}\) everywhere nonnegative (evaluated on finite Fourier sums through the convergent series of grid-average clusters). Passing to rotated lattice coordinates \(a = \abs{x_1 + x_2}\) and \(b = \abs{x_1 - x_2}\) expresses the Fourier coefficients \(I_x := \mathcal G(\cos(k\cdot x)) = \sum_{j \ge 0} w_{2j+\delta}\) (\(\delta = a \bmod 2\)) in terms of explicit binomial walk weights \(w_m = 16^{-m}\binom{2m}{m}\binom{m}{(m+a)/2}\binom{m}{(m+b)/2}\), which obey the exact two-step recurrence
\[
  4\bigl((m+2)^2 - a^2\bigr)\bigl((m+2)^2 - b^2\bigr)\, w_{m+2}
  = (2m+1)(2m+3)(m+1)(m+2)\, w_m
  \qquad (m \ge \max(a,b)).
\]
Telescoping explicit rational remainder polynomials \(R(m) = P(m)/(B m^d)\) in both signs \(s = \pm 1\) certifies exact integer enclosures
\begin{equation}\label{eq:green-enc}
  v_x \le 10^{12}\, I_x \le v_x + 1
  \qquad \bigl(\norm{x}_\infty < 15\bigr),
\end{equation}
for instance \(1285764496588 \le 10^{12} I_0 \le 1285764496589\).

For a \(D_4\)-symmetric minimizer \(\nu\), let \(c_x := \frac{1}{20} q_{\mathrm{tens}}(\nu; 0, x)\) be the normalized quadrupolar correlation (with \(30 c_x = 3\,\nu(T_{0x} + P_{0x}) - 2\), where at \(x = 0\) the repeated-site contractions \(T_{00} = 3\Id\) and \(P_{00} = \Id\) give \(c_0 = 1/3\)), and define the nonnegative infrared coefficients \(u := (1 - \eta)(c - d)/2 \ge 0\) and \(w := (1 + \eta)(c + d)/2 \ge 0\) together with \(m(k) := u(1 - g(k)) + w(1 + g(k))\). Reflection positivity on even tori~\cite{fss1976,dls1978,kls1988} and weak two-outcome measurements transfer the infrared bound (cf.~\cite{bkn2026} for recent refined Fourier-filter formulations) to \(\nu\): for any real cosine polynomial \(W(k) = \sum_x a_x \cos(k\cdot x)\) and nonnegative continuous \(R(k)\) obeying \(\sqrt{3 m(k)/4}\, W(k) \le R(k)\) everywhere and \(W(0) \le \nu_0\) (\(\nu_0 \ge 0\)), the correlation pairing \(S(W) := \sum_x a_x c_x\) obeys
\begin{equation}\label{eq:signed-filter}
  S(W) \le \mathcal G(R) + \nu_0 B.
\end{equation}
Choosing finite integer Fourier pairs \((P_i, U_i)\) and setting \(\mathcal P := \sum_i \abs{P_i}^2\), \(\mathcal U := \sum_i \abs{U_i}^2\), \(\mathcal C(k) := \sum_i \re(P_i(k) \overline{U_i(k)}) = \sum_x \alpha_x \cos(k\cdot x)\) with nonnegative overlap mass \(\sum_x \alpha_x \ge 0\), \(W := 16\,\mathcal C\) (so \(a_x = 16 \alpha_x\)), and \(R := \mathcal P + 48 m\,\mathcal U = \mathcal P + 12 u \cdot 4(1-g)\mathcal U + 12 w \cdot 4(1+g)\mathcal U\) satisfies \(\sqrt{3 m/4}\, W \le R\) identically by completing the square. Whenever every Fourier mode occurring in \(\mathcal P\) and in the shifted probe polynomials \(4(1\pm g)\mathcal U\) satisfies \(\norm{x}_\infty < 15\), evaluating \(\mathcal G(\mathcal P)\) and \(12\,\mathcal G(4(1\pm g)\mathcal U)\) via the \(10^{12}\)-scaled integer enclosures~\eqref{eq:green-enc} produces an exact rational inequality of the form \(16 L \sum_x \alpha_x c_x \le F + u M_- + w M_+ + 16 L B \sum_x \alpha_x\) with \(L = 10^{12}\), where \(M_\pm\) include the factor \(12\) multiplying the enclosure costs for \(4(1\pm g)\mathcal U\).

\subsection{Shared stationary commutators and convex interpolation}\label{subsec:interpolation}

To bound \(5c\) at the left endpoint \(\alpha = 0\) and \(5c + \frac{3}{4}d\) at the right endpoint \(\alpha = 1/4\), we combine the signed infrared filter~\eqref{eq:signed-filter} with three families of certified finite positive semidefinite forms on \(\nu\): point-group-symmetrized integer Gram matrices over local color-contraction words (built from \(3{,}867\) words / \(532\) \(D_4\)-orbits at \(\alpha = 0\) and \(5{,}805\) words / \(797\) \(D_4\)-orbits on \(\{x : \abs{x}^2 \le 13\}\) at \(\alpha = 1/4\)), static squares on \(10\times 10\) patches, and bond-reflection squares on \(5\times 9\) patches. Local moment positivity and commutator constraints similarly underlie semidefinite approaches to certified equilibrium bounds in infinite quantum lattice systems~\cite{ffs2024}; here we pair finite dual certificates with signed infrared filters and impose a common commutator list at both coupling endpoints.

The key obstacle to covering the full interval \(\eta \in [0, 1/4]\) without assuming monotonicity in \(\eta\) is that local stationarity identities \(\re\,\nu([H, W_i]) = 0\) depend linearly on \(\eta\). Decomposing the \(K = 1\) Hamiltonian as \(H = H_0 + \eta H_1\) with \(H_1 = \frac{1}{2}\sum_b (T_b - P_b)\), any signed list \(\sum_i h_i W_i\) satisfies \(2\,\re\,\nu([H_\alpha, \sum_i h_i W_i]) = (\alpha - \eta) R(\nu)\) in a minimizer at coupling \(\eta\), where the real commutator drift \(R(\nu) := 2\,\re\,\nu([H_1, \sum_i h_i W_i]) = \re\,\nu([\sum_b (T_b - P_b), \sum_i h_i W_i]) \in \R\) has unknown sign and magnitude. We solve this cleanly by enforcing the \emph{exact same list} of \(2{,}914\) signed local commutators \(\{h_i W_i\}_{i=1}^{2914}\) at both endpoints \(\alpha = 0\) and \(\alpha = 1/4\). All integer Gram contractions, \(D_4\) orbit sums, and residual cancellations are verified in exact scaled-integer arithmetic with common scale \(Q = 2^{90}\) (absorbing explicit residual allowances \(3/2097152\) at \(\alpha = 0\) and \(3/65536\) at \(\alpha = 1/4\) directly into the constant terms).

Assuming \(B \le B_*(\eta) = W(1 - 4\eta)/20\) and using the elementary bounds \(0 \le c \le 1/4\) and \(0 \le d \le 1/2\) (which follow from the five-site star inequality \(5c + 3d \le 7/6\) and the two-site exchange inequality \(5c - 3d \le 2/3\) from \(T \le \Id\), together with Strip~I), the two endpoint certificates yield, in one and the same state \(\nu\) at any \(\eta \in [0, 1/4]\),
\begin{align}
  5c &\le X_0(\eta) + \eta\Bigl(\lambda_0 c + \mu_0 d + \frac{4R}{Q}\Bigr),\label{eq:left-plane}\\
  5c + \frac{3}{4}d &\le X_{1/4}(\eta) + \Bigl(\eta - \frac{1}{4}\Bigr)\Bigl(\lambda_{1/4} c + \mu_{1/4} d + \frac{4R}{Q}\Bigr),\label{eq:right-plane}
\end{align}
where the exact upward-rounded rational polynomials \(X_\alpha(\eta)\) and drift slopes \(\lambda_\alpha, \mu_\alpha\) are listed in Table~\ref{tab:endpoints}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Exact certified rational coefficients (multiplied by \(10^9\)) of the two endpoint supporting planes~\eqref{eq:left-plane}--\eqref{eq:right-plane} after absorbing the \(2^{90}\)-scaled residual allowances (\(3/2097152\) at \(\alpha = 0\), \(3/65536\) at \(\alpha = 1/4\)). Both planes share the same \(2{,}914\) stationary commutators.}
\label{tab:endpoints}
\begin{tabular}{@{}lrr@{}}
\toprule
Coefficient (multiplied by \(10^9\)) & Left endpoint (\(\alpha = 0\)) & Right endpoint (\(\alpha = 1/4\)) \\
\midrule
Constant term of \(X_\alpha(\eta)\) & \(764{,}019{,}078\) & \(825{,}338{,}151\) \\
Linear \(\eta\) coefficient of \(X_\alpha(\eta)\) & \(-104{,}265{,}223\) & \(-81{,}206{,}653\) \\
Quadratic \(\eta^2\) coefficient of \(X_\alpha(\eta)\) & \(126{,}931{,}577\) & \(98{,}860{,}275\) \\
Upward-rounded drift \(\lambda_\alpha\) & \(131{,}554{,}287\) & \(78{,}105{,}065\) \\
Upward-rounded drift \(\mu_\alpha\) & \(137{,}679{,}365\) & \(81{,}253{,}987\) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.55,6.20);

  \fill[nemfill!80]
    (1.150,0.962) -- (1.822,2.637) -- (2.494,3.584) -- (3.168,3.833)
    -- (3.838,5.040) -- (4.510,5.610) -- (5.182,5.569) -- (5.854,4.947)
    -- (6.597,3.618) -- (7.198,3.811) -- (7.870,3.561) -- (8.542,2.847)
    -- (9.214,1.699) -- (9.550,0.971)
    -- (9.550,0.971) -- (9.214,1.382) -- (8.542,1.964) -- (7.870,2.206)
    -- (7.198,2.082) -- (6.597,1.640) -- (5.854,2.780) -- (5.182,3.347)
    -- (4.510,3.447) -- (3.838,3.055) -- (3.168,2.149) -- (2.494,2.329)
    -- (1.822,1.942) -- (1.150,0.962) -- cycle;

  \draw[midgray!75,densely dotted,line width=0.65pt] (3.168,0.95) -- (3.168,6.20);
  \draw[midgray!75,densely dotted,line width=0.65pt] (6.597,0.95) -- (6.597,6.20);

  \draw[nemblue,line width=1.3pt]
    (1.150,0.962) -- (1.822,2.637) -- (2.494,3.584) -- (3.168,3.833)
    -- (3.838,5.040) -- (4.510,5.610) -- (5.182,5.569) -- (5.854,4.947)
    -- (6.597,3.618) -- (7.198,3.811) -- (7.870,3.561) -- (8.542,2.847)
    -- (9.214,1.699) -- (9.550,0.971);

  \draw[nemplum,densely dashed,line width=1.1pt]
    (1.150,0.962) -- (1.822,1.942) -- (2.494,2.329) -- (3.168,2.149)
    -- (3.838,3.055) -- (4.510,3.447) -- (5.182,3.347) -- (5.854,2.780)
    -- (6.597,1.640) -- (7.198,2.082) -- (7.870,2.206) -- (8.542,1.964)
    -- (9.214,1.382) -- (9.550,0.971);

  \fill[nemverm] (1.150,0.962) circle (2.2pt);
  \fill[nemverm] (9.550,0.971) circle (2.2pt);
  \draw[nemblue,fill=white,line width=0.8pt] (3.168,3.833) circle (1.9pt);
  \draw[nemblue,fill=white,line width=0.8pt] (6.597,3.618) circle (1.9pt);
  \draw[nemplum,fill=white,line width=0.8pt] (3.168,2.149) circle (1.9pt);
  \draw[nemplum,fill=white,line width=0.8pt] (6.597,1.640) circle (1.9pt);

  \node[font=\scriptsize,text=subgray] at (2.42,5.88) {Strip~I};
  \node[font=\scriptsize,text=subgray] at (4.88,5.88) {Strip~II};
  \node[font=\scriptsize,text=subgray] at (8.07,5.88) {Strip~III};

  \draw[nemblue,line width=1.3pt] (6.65,5.32) -- (7.02,5.32);
  \node[anchor=west,font=\scriptsize] at (7.07,5.32) {\(d = 4/125\)};

  \draw[nemplum,densely dashed,line width=1.1pt] (6.65,4.90) -- (7.02,4.90);
  \node[anchor=west,font=\scriptsize] at (7.07,4.90) {\(d = 161/1000\)};

  \fill[nemverm] (6.835,4.48) circle (2.0pt);
  \node[anchor=west,font=\scriptsize] at (7.07,4.48) {Ends \(\ge 2.3{\cdot}10^{-6}\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.12) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.55,6.20);

\foreach \ev/\el in {0/0.00, 0.05/0.05, 0.10/0.10, 0.15/0.15, 0.20/0.20, 0.25/0.25} {
  \pgfmathsetmacro{\xx}{1.15+33.6*\ev}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.20) -- (\xx,6.07);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\el\)};
}
\foreach \ev in {0.025,0.075,0.125,0.175,0.225} {
  \pgfmathsetmacro{\xx}{1.15+33.6*\ev}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.20) -- (\xx,6.13);
}
\node[font=\footnotesize] at (5.35,0.28) {Coupling parameter \(\eta = 1 + 2J/K\)};

\foreach \mv/\ml in {0/0, 2/2, 4/4, 6/6, 8/8, 10/10} {
  \pgfmathsetmacro{\yy}{0.95+0.525*\mv}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.55,\yy) -- (9.42,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\ml\)};
}
\foreach \mv in {1,3,5,7,9} {
  \pgfmathsetmacro{\yy}{0.95+0.525*\mv}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.55,\yy) -- (9.48,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.34,3.58) {Certified energy margin \(\Delta G(\eta, d)\ (\times 10^{-4})\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.95,6.18) {(b)};

\begin{scope}[shift={(10.22,1.20)}]

  \fill[nemfill!55] (0.40,0.35) rectangle (3.90,2.25);
  \fill[nemfill!55] (0.40,2.35) rectangle (3.90,4.25);

  \draw[nemverm,line width=1.1pt,rounded corners=3pt,fill=nemvermfill,fill opacity=0.75]
    (1.37,1.35) rectangle (1.97,3.25);

  \draw[nemblue,line width=1.25pt] (0.40,1.30) -- (3.90,1.30);
  \draw[nemblue,line width=1.25pt] (0.40,3.30) -- (3.90,3.30);

  \foreach \xx in {0.72,1.67,2.62,3.57} {
    \draw[black!55,line width=0.65pt] (\xx,0.55) -- (\xx,4.05);
  }
  \foreach \yy in {0.55,1.05,1.55,2.05,2.55,3.05,3.55,4.05} {
    \draw[black!40,line width=0.55pt] (0.72,\yy) -- (3.57,\yy);
  }

  \foreach \xx in {0.72,1.67,2.62,3.57} {
    \foreach \yy in {0.55,1.05,1.55,2.05,2.55,3.05,3.55,4.05} {
      \fill[black] (\xx,\yy) circle (1.7pt);
    }
  }
  \foreach \yy in {1.55,2.05,2.55,3.05} {
    \fill[nemverm] (1.67,\yy) circle (2.1pt);
  }

  \node[anchor=west,font=\scriptsize,text=nemblue] at (3.96,3.30) {Strip \(r{+}1\)};
  \node[anchor=west,font=\scriptsize,text=nemblue] at (3.96,1.30) {Strip \(r\)};
  \node[anchor=south,font=\scriptsize\bfseries,text=nemverm] at (1.67,4.38) {4-spin seam \(\Phi\)};
  \draw[nemverm,->,line width=0.6pt] (1.67,4.34) -- (1.67,3.30);

  \node[anchor=north,font=\scriptsize,text=subgray,align=center] at (2.15,0.08)
    {Aux.\ reset kernel \(K\) along strips\\[-1pt]
     + unital coupler \(\Phi\) across seams};
\end{scope}
\end{tikzpicture}
\caption{Certified interpolation margin and width-four variational strip construction across \(\eta = 1 + 2J/K \in [0, 1/4]\).
\textbf{(a)} Exact certified energy-gain contradiction margin \(\Delta G(\eta, d) > 0\) (in units of \(10^{-4}\)) obtained after canceling the shared \(2{,}914\)-commutator drift \(R\) between~\eqref{eq:left-plane} and~\eqref{eq:right-plane}, evaluated at the two extreme dipole bounds \(d = 4/125\) (solid blue) and \(d = 161/1000\) (dashed plum). Vertical dotted lines mark the switching points between Strips~I, II, and~III (Table~\ref{tab:strips}); the margin remains strictly positive throughout \([0, 1/4]\), attaining its global minimum \(2.3207 \times 10^{-6}\) at \(\eta = 0\) and reaching \(3.9544 \times 10^{-6}\) at \(\eta = 1/4\) (vermilion dots).
\textbf{(b)} Schematic of two stacked width-four horizontal strips (pale blue bands) governed by the stationary auxiliary reset kernel \(K\) (solid blue horizontal spines), coupled vertically across each seam by a four-spin unital completely positive map \(\Phi\) (vermilion box) pairing the upper two spins of strip \(r\) with the lower two spins of strip \(r+1\).}
\label{fig:certificates}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main-order}(2)--(3)]
First consider the two endpoints directly, where the commutator factor \((\eta - \alpha)\) vanishes identically. At \(\eta = 0\) (\(j = -1/2\)), comparing Strip~I (\(5c \ge 0.7640213987\)) against the unrounded left-endpoint certificate without assuming \(B \le B_*(0)\) gives
\[
  \btens(\nu) = 20 B
  \ge \frac{27698259370959192046896487011511858129}{60608705463147389671827590400000000000}
  \approx 0.4570013360 > \frac{457}{1000}.
\]
At \(\eta = 1/4\) (\(j = -3/8\)), comparing Strip~III (\(5c + \frac{3}{4}d \ge 0.8112192093\)) against the right-endpoint certificate together with the five-site star bound \(5c + 3d \le 7/6\) and the two-site exchange bound \(5c - 3d \le 2/3\) gives
\[
  \btens(\nu) = 20 B
  \ge \frac{2383747702263056739775657684273398469}{188819627216897442255122304000000000000}
  \approx 0.0126244699 > \frac{631}{50000}.
\]

Now let \(\eta \in [0, 1/4]\) be arbitrary, and assume for contradiction that \(B \le B_*(\eta)\). Taking the convex combination \((1 - 4\eta)\cdot\eqref{eq:left-plane} + 4\eta\cdot\eqref{eq:right-plane}\) in the same state \(\nu\) cancels the unknown real commutator drift \(4R/Q\) identically:
\begin{equation}\label{eq:conv-cancel}
  5c + 3\eta d
  \le (1 - 4\eta) X_0(\eta) + 4\eta X_{1/4}(\eta)
      + \eta(1 - 4\eta)\bigl[a\, c + b\, d\bigr],
\end{equation}
where \(a := \lambda_0 - \lambda_{1/4} = 26724611/500000000 < 1\) and \(b := \mu_0 - \mu_{1/4} = 28212689/500000000\). Using \(c = (5c + 3\eta d - 3\eta d)/5\), let \(g(\eta)\) be the active strip lower bound from Table~\ref{tab:strips} (so \(g(\eta) \le 5c + 3\eta d\)). Since \(1 - \eta(1 - 4\eta) a/5 \ge 0\), substituting \(g(\eta) \le 5c + 3\eta d\) into~\eqref{eq:conv-cancel} yields \(\Delta G(\eta, d) \le 0\), where
\begin{equation}\label{eq:net-def}
  \Delta G(\eta, d)
  := g(\eta) - (1 - 4\eta) X_0(\eta) - 4\eta X_{1/4}(\eta)
     - \eta(1 - 4\eta)\left[\frac{a}{5}\, g(\eta) + \Bigl(b - \frac{3\eta a}{5}\Bigr) d\right].
\end{equation}
Combining the five-site star bound \(5c + 3d \le 7/6\) and the two-site exchange bound \(5c - 3d \le 2/3\) with Strip~I confines \(d \in [4/125, 161/1000]\) across all \(\eta \in [0, 1/4]\). Because \(\Delta G(\eta, d)\) is affine in \(d\), showing \(\Delta G(\eta, 4/125) > 0\) and \(\Delta G(\eta, 161/1000) > 0\) on each of the three subintervals in Table~\ref{tab:strips} suffices to obtain a contradiction. Each of these six rational cubic polynomials (plotted in Figure~\ref{fig:certificates}(a)) is represented in a degree-four Bernstein basis on its subinterval with nonnegative coefficients~\cite{cargoshisha1966} plus an explicit retained constant remainder \(10^{-10}\), certifying \(\Delta G(\eta, d) > 0\) throughout \([0, 1/4]\). Therefore \(\btens(\omega) = 20 B > W(1 - 4\eta)\) (and in particular \(\btens(\omega) \ge W(1 - 4\eta)\)) for every \(\omega \in \Bulk(J,K) \cup \Min(J,K)\), which also implies the coarser bound \(\frac{1}{250} + \frac{4}{25}(s + s^2) \le W(s)\) on \(s \in [0,1]\).
\end{proof}

\section{Discussion}\label{sec:discussion}

The four theorems proved in this paper connect seemingly distinct observables of a two-dimensional quantum spin nematic directly to one microscopic lattice Hamiltonian~\eqref{eq:intro-H}. We conclude by highlighting the physical picture that emerges and the principal open questions that remain.

\subsection{Ballistic spin response without dipolar magnetism}\label{subsec:spin-superfluid}

A defining paradox of a quantum spin nematic is that its ground state carries zero static dipolar magnetization while breaking continuous \(SU(2)\) spin-rotation symmetry spontaneously~\cite{andreev1984,penc2011}. Theorems~\ref{thm:main-order}, \ref{thm:main-transport}, and~\ref{thm:main-decay} resolve this tension quantitatively in two dimensions: throughout \(-1/2 \le J/K \le -3/8\), dipolar spin correlations decay at least as \(5500/r\) in real space (for every spin-axis pair, even without rotational invariance), yet the optical spin Drude weight remains strictly positive, obeying \(D_e(a)/K \ge 10\,b_A \ge 1/160\) in spin-rotation-invariant states and the rotation-free pair quota \((D_e(a) + D_f(b))/K \ge 15\,b_A (1 - \abs{a\cdot b})\) in arbitrary translation-invariant minimizers.

Physically, the directional weight \(2\int p^2 \abs{a \times n}^2\, d\mu\) matches the expected Goldstone structure of a uniaxial nematic~\cite{ivanov2003,sonin2010}: rotations generated by \(a \cdot \mathbf S\) parallel to the director \(n\) leave the uniaxial order tensor invariant and need not carry a ballistic supercurrent, whereas rotations generated by axes perpendicular to \(n\) tilt the director and are expected to couple to the two transverse spin-wave modes (our theorem proves the directional lower bound rigorously without establishing an exact Goldstone mode count). Because no single unit axis \(n \in S^2\) can be parallel to two orthogonal vectors \(a, b \in S^2\), the pair quota~\eqref{eq:intro-pair} guarantees ballistic spin transport along at least one of any two orthogonal spin axes even in a pure symmetry-broken state with a fixed director. Equally important, Theorem~\ref{thm:main-transport}(1) derives this ballistic response directly from the imaginary-frequency uniform-current Kubo formula~\eqref{eq:kubo-eq} without invoking any unproven equality with a static boundary-twist helicity modulus, providing a rigorous zero-temperature counterpart to earlier Schwinger-boson and Green--Kubo transport studies of the square-lattice ferroquadrupolar phase~\cite{lima2016,lima2021}.

Spin-\(1\) bosons with antiferromagnetic spin-dependent interactions, such as \({}^{23}\mathrm{Na}\), provide a microscopic route to bilinear--biquadratic exchange in optical lattices~\cite{imambekov2003}. At fixed filling, the effective exchange ratio \(J/K\) is determined by the atomic scattering lengths in the leading superexchange approximation (yielding \(J/K \approx -0.92\) for \({}^{23}\mathrm{Na}\), within the ferroquadrupolar window \(-1 < J/K < 0\) though outside the present certified subinterval \([-1/2, -3/8]\)), so reaching the certified coupling range experimentally would require tuning the interaction parameters.

\subsection{Stochastic loop geometry and transport}\label{subsec:loop-geometry}

Theorem~\ref{thm:main-loops} establishes an exact microscopic bridge between the probabilistic random-loop representation~\cite{toth1993,an1994,ueltschi2013} and the quantum-mechanical order and transport observables in the very same infinite-volume state: along any locally converging subsequence of cooled ground-space traces on even tori, the limiting second time-zero loop moment \(x = \lim \E[\sum_\gamma z_\gamma^2]\) equals \(3\,b_A\) identically and bounds the isotropic optical spin Drude weight via \(10\,x \le 3\,D_e(a)/K\). Moreover, pairing the second and third moments in Lemma~\ref{lem:joint-size} avoids the severe loss of scale suffered by single-moment Markov inequalities, certifying across the entire interval \(-1/2 \le J/K \le -3/8\) that a single loop occupies at least \(3\%\) of all time-zero sites with probability exceeding \(1/60000\) on all sufficiently large even tori at sufficiently low temperature (with a torus-dependent cooling threshold \(\beta_0(M)\)).

This provides a rigorous two-dimensional counterpart to the high-dimensional random-loop picture of Ueltschi~\cite{ueltschi2013} and the analytical and quantum Monte Carlo Poisson--Dirichlet studies of Caci, M\"uhlbacher, Ueltschi, and Wessel~\cite{caci2023}. Notice also how the exact thirteen-ray weighted angular quadrature in Lemma~\ref{lem:angular} extracts the angular factors \(4/45\) and \(16/945\) algebraically from discrete rotations, tying the loop-occupation moments directly to \(\int p^2\,d\mu\) and \(\int p^3\,d\mu\) without any assumption on the form of the limiting loop-size distribution.

\subsection{Open problems}\label{subsec:open}

Several natural mathematical-physics questions remain open beyond the results proved here:
\begin{enumerate}
  \item \emph{Extending the certified coupling interval.} Numerical studies~\cite{harada2002,niesen2017} place the ferroquadrupolar phase across the entire open interval \(-1 < J/K < 0\). Pushing certified quadrupolar order beyond \(J/K = -3/8\) toward the pure biquadratic limit \(J/K \to 0^-\) (or into the regime \(-1 < J/K < -1/2\) approaching the ferromagnetic swap point \(J/K \to -1^+\), where the antisymmetric bond-reflection coefficient \(1 + 2J/K\) turns negative and our reflection-positivity mechanism no longer applies) remains open.
  \item \emph{Sharper dipolar decay exponents.} Flavor-wave and spin-wave analyses of the ferroquadrupolar phase yield a transverse equal-time spin structure factor scaling linearly with \(\abs{k}\) at small wave number (obtained explicitly on the triangular lattice in~\cite{lauchli2006}; see also~\cite{chubukov1990,ivanov2003,pires2015}), corresponding in two dimensions to an \(O(r^{-3})\) real-space dipolar tail, whereas Theorem~\ref{thm:main-decay} yields the unconditional bound \(5500/r\). Establishing a faster algebraic exponent rigorously in two dimensions remains open and is not achieved by the present first-moment Gaussian domination and segment-thickening argument.
  \item \emph{Static helicity modulus and finite-temperature crossovers.} Relating the imaginary-frequency optical Drude weight \(D_e(a)\) of Theorem~\ref{thm:main-transport} rigorously to the static boundary-twist spin stiffness, and characterizing how the macroscopic time-zero loops of Theorem~\ref{thm:main-loops} cross over to finite correlation lengths at positive temperature (consistent with the Mermin--Wagner theorem~\cite{mermin1966,fp1981} and continuous-symmetry correlation decay~\cite{bfu2017}), remain important challenges.
  \item \emph{Full limiting loop-size distribution.} Determining whether the ranked macroscopic time-zero loop fractions converge in the zero-temperature thermodynamic limit to a scaled \(\mathrm{PD}(3/2)\) distribution whose total macroscopic mass matches the amplitude distribution of \(p\) in the uniaxial order law~\cite{ueltschi2015,caci2023} lies beyond the second- and third-moment identities derived here.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All eighteen formal comparison targets underlying the theorems and propositions of this paper have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{spin1-nematic-transport-lean} (revision \code{14f846d}, \url{https://github.com/takkyu2/spin1-nematic-transport-lean}; archived on Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25669291}{10.5281/zenodo.25669291}). No result from the mathematical-physics literature is assumed as an axiom, and no floating-point optimization or external solver output is trusted during verification: every numerical tensor, Gram matrix factor, stationary commutator list, Green enclosure, and Bernstein decomposition is stored as exact integer or rational literals inside Lean source files and checked by the Lean kernel.

\subsection{Declaration concordance}\label{subsec:concordance}

The standalone specification \code{Challenge.lean} (668 physical lines, 29,787 bytes) imports only \code{Mathlib}, defines the microscopic model, state classes, order laws, local excitation compressions, optical Kubo limits, real-space spin correlations, and random-loop observables in the \code{Nematic} namespace, and places a single intentional \code{sorry} placeholder at each of the eighteen comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} imports no part of \code{Challenge.lean}, repeats the model definitions verbatim in \code{Nematic/Model.lean}, and proves all eighteen targets from 1,044 modules under \code{Nematic/} with zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}, depending exclusively on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Table~\ref{tab:concordance} maps all eighteen comparison targets in exact \code{comparator.json} order to the numbered theorems and propositions of this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance for all eighteen comparison targets in the \code{Nematic} namespace (\code{Challenge.lean} and \code{Solution.lean}, in exact \code{comparator.json} order).}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Nematic.*}) & Paper result & Summary \\
\midrule
1 & \code{model_faithfulness} & \S\ref{subsec:states} & Spin Hermiticity, Casimir \(2\), \(S^a S^b\)/\(Q^{ab}\) formulas, torus geometry, gain identity \\
2 & \code{nonvacuity} & Prop.~\ref{prop:model-basic}(1) & Existence of finite ground states, local limits, \(\Bulk(J,K)\), and \(\Min(J,K)\) \\
3 & \code{periodic} & Prop.~\ref{prop:model-basic}(2) & \(\Bulk(J,K) \subseteq \Min(J,K)\) for \(K > 0\), \(-1 < J/K < 0\) \\
4 & \code{bragg_intensity} & Prop.~\ref{prop:bragg-comp}(1) & Nonnegativity, window infimum, and square-window limit for \(\btens\) \\
5 & \code{optical_formula} & Thm.~\ref{thm:optical} & Ordered optical limits, Kubo equivalence, resolution independence, Herglotz form \\
6 & \code{transport} & Thm.~\ref{thm:main-transport}(2) & \(\btens = \frac{8}{3}\int p^2 d\mu\), \(D_e(a)/K \ge 2\int p^2\abs{a\times n}^2 d\mu\), trace \(\ge 30 b_A\), isotropic \(\ge 10 b_A\) \\
7 & \code{pair_transport} & Thm.~\ref{thm:main-transport}(3) & Rotation-free pair quota \((D_e(a)+D_f(b))/K \ge 15 b_A(1-\abs{a\cdot b})\) \\
8 & \code{spin_decay} & Thm.~\ref{thm:main-decay} & Scalar spin-dipole decay \(\abs{\omega(\mathbf S_0 \cdot \mathbf S_x)} \le 5500/r\) (\(r \ge 2\); internal \(\min(2,5340/r)\)) \\
9 & \code{directional_decay} & Thm.~\ref{thm:main-decay} & Arbitrary unit-axis decay \(\abs{\omega((a\cdot \mathbf S_0)(b\cdot \mathbf S_x))} \le 5500/r\) (\(r \ge 2\)) \\
10 & \code{loop_identities} & Thm.~\ref{thm:main-loops}(1) & Loop series convergence, \(\beta\to\infty\) cooling, \(\lim m_2 = 3 b_A\), \(\lim m_3 = \frac{8}{35}\int p^3 d\mu\) \\
11 & \code{order_half} & Thm.~\ref{thm:main-order}(3) & Sharpened left-endpoint bound \(\btens \ge 457/1000\) at \(J/K = -1/2\) \\
12 & \code{order_terminal} & Thm.~\ref{thm:main-order}(3) & Sharpened right-endpoint bound \(\btens \ge 631/50000\) at \(J/K = -3/8\) \\
13 & \code{component_intensity} & Prop.~\ref{prop:bragg-comp}(2) & For TI isotropic states and real symmetric traceless \(A, B\): \(\re\,\omega(A_x B_y) = \frac{1}{20}\tr(AB) q_{\mathrm{tens}}\) and window limit \(b_A\tr(AB)\) \\
14 & \code{broad_order} & Thm.~\ref{thm:main-order}(2) & Coupling-dependent bound \(\btens \ge \frac{1}{250} + \frac{4}{25}(s+s^2)\) on \([-1/2, -3/8]\) \\
15 & \code{refined_order} & Thm.~\ref{thm:main-order}(2) & Sharper coupling-dependent bound \(\btens \ge W(s) = \frac{1}{80} + \frac{1}{4}s + \frac{7}{36}s^2\) \\
16 & \code{observable_bounds} & Thms.~\ref{thm:main-transport}--\ref{thm:main-loops} & Uniform axis-sum Drude (\(\sum_i D_e(e_i)/K \ge 3W/2\), isotropic \(D_e(a)/K \ge W/2 \ge 1/160\)), loop moments, \(10x \le 3 D_e(a)/K\), single-moment tails \\
17 & \code{slice_tail} & Thm.~\ref{thm:main-loops}(2) & Joint second/third moment loop-occupation tail criterion~\eqref{eq:intro-tail} \\
18 & \code{large_slice} & Thm.~\ref{thm:main-loops}(2) & \(P_{M,\beta}(3/100) > 1/60000\) and \(P_{M,\beta}(1/64) > 1/25000\) across \([-1/2, -3/8]\) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Section-by-section module map}\label{subsec:module-map}

To keep the main exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} free of code identifiers and implementation metaphors, Table~\ref{tab:module-map} collects the exact mapping between each mathematical component in the text and the underlying Lean modules and verification scripts in \code{spin1-nematic-transport-lean}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section mapping between mathematical stages in Sections~\ref{sec:model}--\ref{sec:order} and the corresponding Lean modules and scripts in \code{spin1-nematic-transport-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules, declarations, and scripts \\
\midrule
\S\ref{subsec:states}--\ref{subsec:bragg-comp} & Model, existence, periodic minimality, Bragg, component identity & \code{Challenge.lean}, \code{Nematic/Model.lean}, \code{Algebra.lean}, \code{Ground.lean}, \code{Density.lean}, \code{Perron.lean}, \code{Thermodynamics.lean}, \code{Bragg.lean}, \code{Frame.lean}, \code{InvariantPair.lean}, \code{Component.lean} \\
\S\ref{subsec:order-law} & Spatial averages, conditioning, uniaxial order laws & \code{Nematic/OrderMean.lean}, \code{OrderLift.lean}, \code{OrderFace.lean}, \code{OrderAxis.lean}, \code{Orientation.lean}, \code{Axis.lean}, \code{OrderLaw.lean}, \code{OrderTensor.lean}, \code{OrderRotation.lean} \\
\S\ref{subsec:compression}--\ref{subsec:kubo} & Local compression, factorial kernels, Kubo formula & \code{Nematic/LocalSpectral.lean}, \code{Compression.lean}, \code{BondExpansion.lean}, \code{Iterates.lean}, \code{CommKernel.lean}, \code{Conservation.lean}, \code{MomentMatch.lean}, \code{Probes.lean}, \code{OpticalMoments.lean}, \code{Growth.lean}, \code{KuboApproximation.lean}--\code{KuboProducts.lean}, \code{Optical.lean}, \code{Continuity.lean}, \code{Diamagnetic.lean}, \code{CurrentMoment.lean}, \code{UniformCurrent.lean}, \code{OpticalFormula.lean} \\
\S\ref{subsec:ward} & Ward inequality, directional Drude, pair quota & \code{Nematic/KuboWard.lean}, \code{WindowWard.lean}, \code{WardBound.lean}, \code{MixWard.lean}, \code{Drude.lean}, \code{IsotropicDrude.lean}, \code{Transport.lean}, \code{AxisPair.lean} \\
\S\ref{subsec:inf-rp} & Weighted energy capacity, infinite-volume bond reflection & \code{Nematic/WeightedBond.lean}--\code{WeightedEmbedding.lean}, \code{MirrorRadius.lean}, \code{MirrorCapacity.lean}, \code{MirrorRoom.lean}, \code{RoomGap.lean}, \code{RoomSelection.lean}, \code{CompletionC.lean}, \code{MirrorDouble.lean}, \code{MirrorJordan.lean}, \code{MirrorSpin.lean}, \code{MirrorStep.lean}--\code{MirrorTest.lean}, \code{ReflectionLaw.lean}, \code{ReflectedSpin.lean}, \code{ReflectedAxis.lean} \\
\S\ref{subsec:propagation}--\ref{subsec:counting} & Finite propagation, low-pass filter, rectangle doubling, \(1/r\) decay & \code{Nematic/Evolution.lean}, \code{Signal.lean}, \code{Truncation.lean}, \code{ModeNorm.lean}, \code{ModeWave.lean}, \code{ModeSine.lean}, \code{SineFilter.lean}, \code{LowPass.lean}, \code{Gradient.lean}, \code{GradientCap.lean}, \code{ProbePower.lean}, \code{Translate.lean}, \code{WindowVariance.lean}, \code{Rectangles.lean}, \code{Thicken.lean}, \code{LineAverage.lean}, \code{TimeCut.lean}, \code{Separated.lean}, \code{ExtremeFace.lean}, \code{SpinFrame.lean}, \code{ClearAxis.lean}, \code{Majorant.lean}, \code{Counting.lean}, \code{FullDecay.lean}, \code{SpinDecay.lean}, \code{SpinTrace.lean}, \code{DirectionalDecay.lean} \\
\S\ref{sec:loops} & Random loops, uniform window comparison, 13-ray quadrature, joint tail & \code{Nematic/LoopGeometry.lean}, \code{LoopPaths.lean}, \code{LoopColours.lean}, \code{LoopSlice.lean}, \code{LoopTransfer.lean}, \code{LoopSum.lean}, \code{Frozen.lean}, \code{Cooling.lean}, \code{GroundTrace.lean}, \code{LoopRotation.lean}, \code{FiniteGradient.lean}, \code{FiniteWindow.lean}, \code{WindowShift.lean}, \code{WindowScale.lean}, \code{WindowWords.lean}, \code{WindowLimit.lean}, \code{ColourLimit.lean}, \code{Angular.lean}, \code{LoopTheorem.lean}, \code{Visible.lean}, \code{Observable.lean}, \code{SizeBias.lean} \\
\S\ref{subsec:strips} & Width-four strips (Strips~I, II, III) & \code{Nematic/QuiltReset.lean}, \code{QuiltTrack.lean}, \code{QuiltRead.lean}, \code{QuiltCoupler.lean}, \code{QuiltSeam.lean}, \code{QuiltTrial.lean}, \code{QuiltLimit.lean}, \code{Weave*} (12 modules), \code{Crossing*} (12 modules), \code{RightBand*} (12 modules) \\
\S\ref{subsec:green-filter}--\ref{subsec:interpolation} & Green enclosures, signed filters, packed Gram/commutator certificates, interpolation & \code{scripts/green.py}, \code{Nematic/Green.lean}--\code{GreenNumbers.lean}, \code{Filtered.lean}, \code{MaskWaves.lean}--\code{MaskLimit.lean}, \code{WireStar.lean}, \code{WireOrbit.lean}, \code{Radix*.lean}, \code{Batch*.lean}, \code{Beam*.lean}, \code{EndpointC*} (216 modules), \code{EndpointB*} (420 modules), \code{West.lean}, \code{Span.lean}, \code{Quarter.lean}, \code{MainWindow.lean}, \code{Consequences.lean}, \code{scripts/margins.py} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Dual-kernel verification record}\label{subsec:verif-record}

The standalone repository was verified on x86-64 Linux on December~26, 2026 via two scripts: \code{VERIFY_JOBS=4 ./scripts/verify.sh} (a single clean four-worker build with one thread per Lean process, compiling all 1,046 project modules into an isolated temporary directory, checking \code{Axioms.lean}, auditing all 22,709 local kernel declarations in \code{Solution} and 283 non-placeholder declarations in \code{Challenge} via \code{scripts/Interface.lean}, regenerating \code{Nematic/GreenNumbers.lean} and \code{docs/Modules.md} byte-for-byte, and checking exact rational Bernstein margins in \code{scripts/margins.py}) followed by \code{./scripts/compare.sh} (re-verifying input and artifact digests, exporting fresh \code{Challenge.ndjson} and \code{Solution.ndjson} payloads via \code{leanexport}, and running \code{lake comparator} with both Lean's default kernel and \code{con-ron --jobs=2 --verified}).

Table~\ref{tab:verif} summarizes the archived measurements and SHA-256 fingerprints. Standalone English packaging left all 1,048 Lean source files byte-for-byte identical to the VM-verified build (preserving \code{Lean SHA256} unchanged) while updating metadata, documentation, and workflow files, confirmed offline by \code{python3 -B scripts/check.py --manifest} and by the \code{PalomarSubmission} (\code{e6254aed}) static validation suite. These checks constitute a local self-assessment and do not represent independent peer review or a hosted registry runner verdict.

\begin{table}[htbp]
\centering\footnotesize
\caption{Verification measurements and cryptographic fingerprints for the standalone repository (revision \code{14f846d}, Zenodo DOI \href{https://doi.org/10.5281/zenodo.25669291}{10.5281/zenodo.25669291}, Lean~4.36.0 and Mathlib~v4.36.0 on x86-64 Linux).}
\label{tab:verif}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Audit item & Verified value \\
\midrule
Repository checkout & 1,074 files, 351,488,694 bytes (335.21~MiB; limit 500~MiB) \\
Lean source inventory & 1,048 \code{module} files (max 1,019 lines in \code{Nematic/GreenNumbers.lean}); \code{Challenge.lean} 668 lines, 29,787 bytes \\
Clean build and audit (\code{verify.sh}) & 1,771.1~s elapsed, observed peak PSS 15.45~GiB, exit status 0; 22,709 \code{Solution} + 283 \code{Challenge} local declarations audited \\
Dual-kernel replay (\code{compare.sh}) & 8,400.38~s elapsed, observed peak PSS 8.85~GiB, exit status 0; \code{con-ron --jobs=2 --verified} accepted 83,413 exported declarations in 2,233.69~s (\(\approx 37\)~min~14~s), followed by Lean's default kernel (\(\approx 95\)~min~49~s) \\
\code{Lean SHA256} (1,048 Lean files) & \code{6e208035bb27bf938a1a2d8adeb706e06b93933ef4b2c0fd9adb81de7319d368} \\
\code{Inputs SHA256} (1,064 inputs) & \code{81c5a886619d672eddc3642e74fa1a00f71408a0795408768968ecbf7f30c361} \\
\code{LICENSE} SHA-256 & \code{cfc7749b96f63bd31c3c42b5c471bf756814053e847c10f3eb003417bc523d30} (verbatim Apache-2.0) \\
Zenodo archive (v1.0.0) & \href{https://doi.org/10.5281/zenodo.25669291}{doi:10.5281/zenodo.25669291} (\url{https://zenodo.org/records/25669291}) \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}